\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{longtable}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={A fixed nonlocal game with sharp entanglement exponent one}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\numberwithin{equation}{section}
\newtheorem{maintheorem}{Theorem}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\title[A fixed game with entanglement exponent one]{A fixed nonlocal game with sharp entanglement exponent one}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{21 December 2026}

\begin{document}
\begin{abstract}
We construct one finite two-player nonlocal game whose entanglement
requirements have sharp power exponent one: the minimum local dimension is $\exp(\varepsilon^{-1+o(1)})$ at failure probability at most $\varepsilon$.  Its binary system has 1160 equations and 1449 variables;
Alice has four answers and Bob has two.  Every finite-dimensional
strategy, including arbitrary mixed states and local POVMs, with
failure probability at most $\varepsilon$ has one-way distillable
entanglement in each direction at least
$c/(\varepsilon\log^\beta(2+1/\varepsilon))$, where
$\beta=2(6+\log_2 107)<26$.
The bound survives a fixed trace-distance perturbation of the state and holds in arbitrary spatial dimension. Explicit pure strategies use $O(1/\varepsilon)$ qubits per party. Maximally entangled strategies use at most
$C\varepsilon^{-1}\log(2+1/\varepsilon)$ ebits.
Thus the minimum one-way distillable entanglement, entanglement cost,
entanglement of formation and logarithm of local dimension all equal
$\varepsilon^{-1+o(1)}$.
The classical value is $3474/3475$. The quantum supremum is one, attained by commuting operators but by no spatial strategy.
The state of any such strategy also certifies the same lower bound on
unassisted quantum capacity when it is prepared by one channel use
from a local reference--input state.
The underlying finitely presented elementary amenable group has an
attainable hyperlinear profile $\exp(\eta^{-2+o(1)})$ at every fixed
positive separation of its central involution.
A traversal of a van Kampen diagram transfers relations to the shared state with error linear in area plus perimeter. Tapering the Schmidt amplitudes at the edge of the finite translation region removes a logarithm from the dimension bound.  The logarithmic exponent follows from the bound of Douglas and
Mghirbi on the Dehn function of Houghton's group.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt

\tableofcontents

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}X>{\raggedleft\arraybackslash}p{.13\textwidth}@{}}
\toprule
\textbf{Setting} & \textbf{Conclusion} & \textbf{Proof}\\
\midrule
Fixed binary game & Distillation in either direction and channel capacity & \ref{thm:configuration-clifford-fixed-game}\\
Spatial strategies & Uniform lower bound on a trace-distance ball & \ref{thm:fixed-ball}\\
Approximate relations & Error linear in diagram size & \ref{thm:walk}\\
Finite witnesses & $O(1/\varepsilon)$ qubits with nonuniform Schmidt weights & \ref{thm:taper}\\
Central involution & Hyperlinear and permutation profiles & \ref{thm:configuration-hyperlinear-exponent-two}, \ref{cor:configuration-central-permutation-profile}\\
Game specification & Complete presentation and exact classical value & \ref{prop:classical}\\
\bottomrule
\end{tabularx}
\end{center}

\section{Introduction}

A fixed nonlocal game can demand an increasing amount of entanglement
as its score approaches its quantum value.  We determine the power
of this growth for one explicit two-player game, with the same power
governing Bell pairs that can be distilled from the state in either
direction.  All questions and answers are fixed while the permitted
failure probability decreases.

For a bipartite state $\omega$, write $D_{A\to B}(\omega)$ and
$D_{B\to A}(\omega)$ for one-way distillable entanglement, in ebits
per copy.  The operations may use many independent copies, with
classical communication restricted to the indicated direction.
Write $E_C$ for entanglement cost and $E_F$ for entanglement of
formation, in the same units.  Put
\[
 \beta=2(6+\log_2 107)<26,\qquad
 L(\varepsilon)=\log_2(2+1/\varepsilon).
\]

\begin{maintheorem}[A fixed game with entanglement exponent one]
\label{main:configuration-game}
There is an explicitly specified two-player linear-system game
$\mathcal C$ with 1160 Alice questions, 1449 Bob questions and
answer alphabets of sizes four and two, and constants
$c,C,\varepsilon_0>0$, with the following properties.

The quantum value is one, and there is no perfect spatial
tensor-product strategy.  Every finite-dimensional strategy on
an arbitrary mixed state $\omega_{AB}$, using arbitrary local
POVMs and having failure probability at most
$0<\varepsilon\leq\varepsilon_0$, satisfies
\begin{equation}\label{eq:main-configuration-distillation}
 \min\{D_{A\to B}(\omega),D_{B\to A}(\omega)\}
                 \geq\frac{c}{\varepsilon L(\varepsilon)^\beta}.
\end{equation}
For every such $\varepsilon$, an explicit strategy on a maximally
entangled state $\Phi_{d(\varepsilon)}$ has failure at most
$\varepsilon$ and
\begin{equation}\label{eq:main-configuration-upper}
               \log_2d(\varepsilon)
                         \leq C\varepsilon^{-1}L(\varepsilon).
\end{equation}

For any one of
\[
 D_{A\to B},\quad D_{B\to A},\quad E_C,\quad E_F,
                       \quad\log_2\dim H_A,\quad\log_2\dim H_B,
\]
let $R(\varepsilon)$ be its infimum over these strategies.
Then $R(\varepsilon)=\varepsilon^{-1+o(1)}$.
In particular, the minimum possible local dimension has order
$\exp(\varepsilon^{-1+o(1)})$ in this power-exponent sense.
\end{maintheorem}

Theorem~\ref{thm:taper} improves the general upper bound to $C/\varepsilon$ for the logarithm of local dimension. Theorem~\ref{thm:fixed-ball} proves the lower bound in both directions on a fixed trace-distance neighborhood of every successful state, with arbitrary spatial dimensions. The quantitative bounds in
\eqref{eq:main-configuration-distillation}--\eqref{eq:main-configuration-upper}
specify the bounds when the upper witness is required to be maximally entangled.  The lower bound is obtained
by a deterministic channel on Alice alone that leaves a system with
large coherent information relative to Bob; the same construction
works with the parties reversed.  The resulting Bell-pair rates
apply directly to the original mixed state.

The channel statement has an explicit preparation hypothesis.
Suppose Alice prepares $\rho_{RA}$ locally and sends $A$ through one
unassisted use of a memoryless channel $\mathcal N$, so that
$\omega_{RB}=(\operatorname{id}\otimes\mathcal N)(\rho_{RA})$.
If measurements on this state attain failure $\varepsilon$ in
$\mathcal C$, then
\[
               Q(\mathcal N)
                    \geq\frac{c}{\varepsilon L(\varepsilon)^\beta}
\]
qubits per use.  The infimum of such capacities also has power
exponent one, because an identity channel prepares the maximally
entangled strategies in~\eqref{eq:main-configuration-upper}.

\subsection{The group and its approximation profile}

Our group has an explicit nontrivial central involution $j$ that
every finite-dimensional exact representation kills.  Its finite
approximate representations retain $j=-I$ exactly.  For a fixed
finite presentation, let
$\operatorname{hlp}_G(j;\delta,\eta)$ denote the smallest dimension
of a unitary assignment with normalized Hilbert--Schmidt error at
most $\eta$ on each relator and separation at least $\delta$ of
$j$ from the identity.  Write $d_-(\eta)$ for the minimum with
$j$ represented exactly by $-I$.

\begin{maintheorem}[An attainable hyperlinear exponent two]
\label{main:configuration-profile}
The construction gives a finitely presented elementary amenable
group $G$ and central involution $j$ for which, with
$\theta=2(6+\log_2 107)<26$,
\[
 \log_2\operatorname{hlp}_G(j;\delta,\eta)
 \geq c\frac{(\delta/\eta)^2}
                   {(\log_2(2+\delta/\eta))^\theta},
 \qquad
 \log_2 d_-(\eta)\leq C\eta^{-2}\log_2(2+\eta^{-1}).
\]
The lower bound holds for $0<\delta\leq2$ and sufficiently large
$\delta/\eta$; the upper bound holds for all sufficiently small
$\eta>0$.  Thus, for every fixed positive separation,
\[
 \operatorname{hlp}_G(j;\delta,\eta)
       =\exp(\eta^{-2+o(1)}),\qquad
 d_-(\eta)=\exp(\eta^{-2+o(1)}).
\]
The analogous normalized-Hamming presentation profile with only
$j$ required to remain a fixed positive distance from the identity
is $\exp(\varepsilon^{-1+o(1)})$.
\end{maintheorem}

\subsection{Sources and mechanism}

Slofstra constructed linear-system games with finite-dimensional
quantum value one and no perfect spatial strategy
\cite{SlofstraNonclosed}.  His restricted embedding of
linear-plus-conjugacy groups into solution groups preserves
finite approximations and the original central sign.  The
quantitative connection between these games and group profiles
was developed by Slofstra and Vidick \cite{SlofstraVidick}.
Their Proposition~4.4(a) already converts normalized
Hilbert--Schmidt relation error $\eta$, with central sign $-I$,
to game failure $O(\eta^2)$ on a maximally entangled state of
the same dimension.  We include a complete sequential-measurement
proof with explicit constants for this established conversion.
Fixed games with growing entanglement dimension were also obtained
from coherent state embezzlement by Ji, Leung and Vidick
\cite{JiLeungVidick} and by Coladangelo \cite{ColadangeloEmbezzlement}.

Douglas and Mghirbi construct the affine configuration action and
its finite presentation, and give the local fillings and finite
affine models used below~\cite{DouglasMghirbiConfiguration}.
Their bound $\delta_{H_3}(n)=O(n^{4+\log_2 107})$
\cite[Theorems~3.2--3.3]{DouglasMghirbiHoughton} yields the exponent
$\beta$ in Theorem~\ref{main:configuration-game}.

We put Clifford generators on every finite
binary configuration of the three Houghton rays.  Its finite
involutory presentation preserves the same central sign throughout
the game embedding.  A configuration window of size $N$ provides
$2^N$ anticommuting words with polynomial relation area.  We
transport these relations on the original strategy state, construct
a regular-Clifford coefficient isometry, and bound the entropy
cost of the exact Clifford twirl.  Keeping the purifying environment
in this entropy calculation gives a local channel with large
coherent information.  One-way hashing then gives the operational
rates in Theorem~\ref{main:configuration-game}.

For the upper bound, every affine hash fibre carries the complete
regular Clifford algebra.  Affine covariance is exact; a pair
relation fails only when its labels collide.  A finite clock
handles the eventual translations, and identity completion on
whole boundary orbits retains exact involutions.  Sequential
measurements convert squared relation error to game failure with
the same order.  These finite models give the matching power in
Theorem~\ref{main:configuration-game} and the upper bound in
Theorem~\ref{main:configuration-profile}.

\section{The exact Clifford matrix factor}
\label{sec:exact-clifford-matrix-factor}

We record the finite-dimensional representation facts used below.
Let $\mathcal A_q$ be the complex unital $*$-algebra generated by
Hermitian involutions $g_1,\ldots,g_q$ with
$g_ag_b=-g_bg_a$ for $a\ne b$.
For $q=2m$ this algebra is $M_{2^m}$; for $q=2m+1$ it is
$M_{2^m}\oplus M_{2^m}$.

Here is a direct verification.  Reordering words and using $g_a^2=1$
shows that the $2^q$ ordered square-free monomials span the algebra.
On $m$ qubits the matrices
\[
 \gamma_{2j-1}=Z^{\otimes(j-1)}\otimes X\otimes I^{\otimes(m-j)},
 \qquad
 \gamma_{2j}=Z^{\otimes(j-1)}\otimes Y\otimes I^{\otimes(m-j)}
\]
satisfy the required relations, where $X,Y,Z$ are the Pauli matrices.
In even rank every nonempty ordered monomial anticommutes with
some generator: choose a generator in its support when its degree
is even and outside its support when its degree is odd.
Its trace is therefore zero.  Products of distinct monomials have
zero trace for the same reason, so all $2^{2m}$ monomials are
Hilbert--Schmidt orthogonal.  They span $M_{2^m}$, proving the
even-rank assertion.

Set $\Omega=i^m\gamma_1\cdots\gamma_{2m}$.  It is a Hermitian
involution that anticommutes with every $\gamma_a$.
In a representation with one further generator, the product of that
generator with $\Omega$ is a commuting Hermitian involution.
Its positive and negative eigenspaces give the two possible types,
in which the final generator is $\Omega$ and $-\Omega$, respectively.
Both types occur in the universal algebra, proving the odd-rank
assertion.  A representation of $M_d$ is a sum of copies of
its defining module: for matrix units $e_{ij}$, an orthonormal
basis of $e_{11}H$ is carried by the $e_{i1}$ to orthonormal bases
of all $e_{ii}H$.  This also constructs the unitary decomposition
$H\simeq\mathbb C^d\otimes K$ explicitly.

Finally, in any representation of the first $2m$ generators,
the conjugations by those generators commute.  Each map
$(\operatorname{id}+\operatorname{Ad}_{\gamma_a})/2$ is the
Hilbert--Schmidt orthogonal projection onto its fixed space.
Their product is therefore the trace-preserving conditional
expectation onto the common commutant.  In the above decomposition,
including any further tensor factor $E$, this product acts by
\begin{equation}\label{eq:even-clifford-twirl}
 T\longmapsto \frac{I_d}{d}\otimes\operatorname{Tr}_{\mathbb C^d}(T).
\end{equation}
In particular, the first even number of generators suffices to
produce a full matrix factor when $q$ is odd.

\noindent Entropy and Holevo information obey data processing under completely positive trace-preserving maps \cite{LindbladEntropy}.  The ordered-projection estimate below is a form of the quantum union bound \cite{GaoUnion,ODonnellVenkateswaran}; its full proof is included.

\section{Clifford entropy from state-dependent relations}
\label{sec:state-dependent-clifford-entropy}

All Hilbert spaces in this section are finite dimensional. The entropy
$S(\rho)=-\operatorname{Tr}(\rho\log\rho)$ uses natural logarithms.
Let $h(t)=-t\log t-(1-t)\log(1-t)$, with $0\log0=0$.
Tensor identities are suppressed when Alice's and Bob's operators act
on their respective spaces.

\begin{lemma}[Averaging ordered reflection products]
\label{lem:bipartite-reflection-word-average}
Let $T_1,\ldots,T_s$ be Hermitian involutions on a Hilbert space,
let $u$ be a unit vector and let $\epsilon_i\in\{1,-1\}$.
For $x\in\{0,1\}^s$ put $T_x=T_1^{x_1}\cdots T_s^{x_s}$.
Then
\[
 2^{-s}\sum_x\|T_xu-(\prod_i\epsilon_i^{x_i})u\|^2
 \le\sum_i\|(T_i-\epsilon_i I)u\|^2.
\]
No commutation hypothesis is imposed on the $T_i$.
\end{lemma}

\begin{proof}
For orthogonal projections $Q_1,\ldots,Q_s$, set
$u_0=u$, $u_i=Q_i u_{i-1}$ and
$d=\sum_i\|(I-Q_i)u\|^2$. Telescoping gives
\[
 1-\langle u,u_s\rangle
   =\sum_i\langle(I-Q_i)u,u_{i-1}-u_i\rangle.
\]
Cauchy--Schwarz and orthogonality imply
\[
 |1-\langle u,u_s\rangle|^2
 \le d\sum_i\|u_{i-1}-u_i\|^2
 =d(1-\|u_s\|^2)
 \le2d(1-\operatorname{Re}\langle u,u_s\rangle).
\]
It follows that
$1-\operatorname{Re}\langle u,Q_s\cdots Q_1u\rangle\le2d$.
Apply this inequality in reverse order to
$Q_i=(I+\epsilon_iT_i)/2$ and expand the product.
The average squared distance in the statement equals twice
one minus the real part of that average inner product, while
$4\|(I-Q_i)u\|^2=\|(T_i-\epsilon_i I)u\|^2$.
\end{proof}

\begin{theorem}[State-dependent Clifford entropy]
\label{thm:state-dependent-clifford-entropy}
Let $q\ge2$, let $|\psi\rangle\in H_A\otimes H_B$ be a unit
vector, and let $A_1,\ldots,A_q$ and $B_1,\ldots,B_q$ be
Hermitian involutions on Alice's and Bob's spaces. Put
\[
 c_i=\|(A_i-B_i)\psi\|,\qquad
 a_{ij}=\|(A_iA_j+A_jA_i)\psi\|,
\]
\[
 \kappa=\sum_i c_i^2,\qquad
 \eta^2=\sum_{i<j}a_{ij}^2,\qquad
 C=\sum_i(q-i)c_i^2.
\]
There is an explicit nonnegative certificate $\Delta$ satisfying
\begin{equation}\label{eq:weighted-clifford-certificate}
 \sqrt\Delta\le\eta+2\sqrt C+\sqrt\kappa
 \le\eta+(2\sqrt{q-1}+1)\sqrt\kappa
\end{equation}
such that, for $\rho_A=\operatorname{Tr}_B|\psi\rangle\langle\psi|$,
\begin{equation}\label{eq:weighted-clifford-entropy}
 S(\rho_A)\ge\lfloor q/2\rfloor\log2
  -q\,h\!\left(\min\left\{\frac\Delta{4q},\frac12\right\}\right).
\end{equation}
The Schmidt rank is therefore at least the exponential of the
right hand side.
\end{theorem}

\begin{proof}
Let $H_0=\ell^2(\{0,1\}^q)$ and define the exact regular
Clifford generators and Alice's coefficient isometry by
\[
 L_a|x\rangle=(-1)^{\sum_{i<a}x_i}|x+e_a\rangle,
 \qquad
 Vv=2^{-q/2}\sum_x|x\rangle\otimes W_x^*v,
 \quad W_x=A_1^{x_1}\cdots A_q^{x_q}.
\]
Every $W_x$ is unitary, so $V^*V=I$. The $L_a$ are
Hermitian involutions and anticommute in pairs. They act on
$H_0\otimes H_A$ through the first factor. Set
\[
 \delta_a=\|(L_aV-VB_a)\psi\|^2,
 \qquad \Delta=\sum_a\delta_a.
\]
Here $B_a$ commutes with $V$ because it acts on Bob's space.

We first estimate the certificate without changing the state.
In each coefficient of $L_aV-VB_a$, multiplication by $W_x$
cancels the bits with index at least $a$. Thus, if
$U_x=A_1^{x_1}\cdots A_{a-1}^{x_{a-1}}$ and
$s_x=(-1)^{\sum_{i<a}x_i}$, then
\begin{equation}\label{eq:weighted-prefix-cancellation}
 \delta_a=2^{-(a-1)}\sum_{x\in\{0,1\}^{a-1}}
      \|U_xA_aU_x^*\psi-s_xB_a\psi\|^2.
\end{equation}
Indeed $W_xW_{x+e_a}^*=U_xA_aU_x^*$, for either value
of the bit $x_a$.

Put $T_i=A_iB_i$, which is a Hermitian involution on the
bipartite space. Its ordered product is
$T_x=U_x(B_1^{x_1}\cdots B_{a-1}^{x_{a-1}})$.
Lemma~\ref{lem:bipartite-reflection-word-average}, first with
all signs positive and then with all signs negative, gives
\[
 \mathbb E_x\|T_x\psi-\psi\|^2\le\sum_{i<a}c_i^2,
\]
\[
 \mathbb E_x\|T_xA_a\psi-s_xA_a\psi\|^2
 \le\sum_{i<a}\|(T_i+I)A_a\psi\|^2
 \le\left(\sqrt{\sum_{i<a}c_i^2}
            +\sqrt{\sum_{i<a}a_{ia}^2}\right)^2.
\]
For the last estimate use
\[
 (T_i+I)A_a\psi
   =A_iA_a(B_i-A_i)\psi+A_i\{A_i,A_a\}\psi
\]
and the triangle inequality in the direct sum over $i$.
Furthermore
\[
 \|U_xA_aU_x^*\psi-T_xA_a\psi\|
 =\|U_x^*\psi-(B_1^{x_1}\cdots B_{a-1}^{x_{a-1}})\psi\|
 =\|\psi-T_x\psi\|.
\]
Minkowski's inequality in the average over $x$ therefore yields
\[
 \sqrt{\delta_a}\le
    2\sqrt{\sum_{i<a}c_i^2}
      +\sqrt{\sum_{i<a}a_{ia}^2}+c_a.
\]
Applying Minkowski again in the sum over $a$ proves
\eqref{eq:weighted-clifford-certificate}.

It remains to turn this estimate into entropy. Write
$|\xi\rangle=(V\otimes I)|\psi\rangle$ and
$\tau=V\rho_A V^*$. The unit vectors $L_a|\xi\rangle$
and $B_a|\xi\rangle$ purify respectively $L_a\tau L_a$
and $\tau$. Their inner product is real and equals
$1-\delta_a/2$, since $L_a$ and $B_a$ are commuting
Hermitian involutions. Their equal mixture has entropy
$h((1-|1-\delta_a/2|)/2)$, which is at most
$h(\min\{\delta_a/4,1/2\})$. Partial trace and then any
quantum channel cannot increase the Holevo information of
this two-state ensemble. Consequently, for every channel $\mathcal E$,
\[
 \chi\left(\tfrac12,\mathcal E(\tau);
                 \tfrac12,\mathcal E(L_a\tau L_a)\right)
 \le h(\min\{\delta_a/4,1/2\}).
\]

The conjugations by the $L_a$ commute. Define
$\mathcal E_a=(\operatorname{id}+\operatorname{Ad}_{L_a})/2$
and $\tau_a=\mathcal E_a\cdots\mathcal E_1(\tau)$.
The entropy increase $S(\tau_a)-S(\tau_{a-1})$ is the
Holevo information of the two unitary-conjugate states
$\tau_{a-1}$ and $L_a\tau_{a-1}L_a$. They are the images
of $\tau$ and $L_a\tau L_a$ under the same preceding channel.
It follows that
\[
 S(\tau_q)-S(\rho_A)
 \le\sum_a h(\min\{\delta_a/4,1/2\})
 \le q\,h(\min\{\Delta/(4q),1/2\}).
\]
The last inequality uses concavity of the function
$t\mapsto h(\min\{t,1/2\})$ on $[0,\infty)$.

Finally, $\tau_q$ commutes with all the exact $L_a$.
Every irreducible complex Clifford module has dimension
$2^{\lfloor q/2\rfloor}$; in odd rank there are two types,
of that same dimension. Each nonzero eigenspace of $\tau_q$
is an invariant module, so each eigenvalue has multiplicity
at least this number. Since $\operatorname{Tr}\tau_q=1$,
its largest eigenvalue is at most $2^{-\lfloor q/2\rfloor}$.
Hence $S(\tau_q)\ge\lfloor q/2\rfloor\log2$, proving
\eqref{eq:weighted-clifford-entropy}.
\end{proof}

\section{Coherent information and one-way distillation}
\label{sec:clifford-coherent-information}

The state-dependent certificate also controls the coherent information
of an explicit local channel.  For a state $\sigma_{QB}$, use
\[
 I(Q\rangle B)_\sigma=S(\sigma_B)-S(\sigma_{QB}),
\]
with natural logarithms.  Let $D_{A\to B}(\omega)$ denote the
one-way distillable entanglement of a bipartite state $\omega$,
measured in ebits per copy: local quantum operations and classical
communication from Alice to Bob act on many independent copies,
and the rate counts asymptotically faithful maximally entangled
qubit pairs.
The hashing inequality \cite[Theorem~10]{DevetakWinter} states
\[
 D_{A\to B}(\sigma)\ge
 \max\{0,I(A\rangle B)_\sigma/\log2\}.
\]

\begin{theorem}[A local channel with certified coherent information]
\label{thm:clifford-coherent-information}
Let $q\ge2$ and let $\omega_{AB}$ be any finite-dimensional
bipartite density matrix.  Let $A_1,\ldots,A_q$ and
$B_1,\ldots,B_q$ be Hermitian involutions on the respective
parties.  Compute the state-dependent errors by
\[
 c_i^2=\operatorname{Tr}\omega(A_i-B_i)^2,
 \qquad
 a_{ij}^2=\operatorname{Tr}\omega
       \{A_i,A_j\}^*\{A_i,A_j\},
\]
and put $\kappa=\sum_i c_i^2$, $\eta^2=\sum_{i<j}a_{ij}^2$
and $C=\sum_i(q-i)c_i^2$.
There is an explicit channel
$\mathcal C_A:\mathcal B(H_A)\to M_d$,
where $d=2^{\lfloor q/2\rfloor}$, depending only on Alice's
observables and a fixed Clifford decomposition, such that
\begin{equation}\label{eq:clifford-coherent-information}
 I(Q\rangle B)_{(\mathcal C_A\otimes\operatorname{id})(\omega)}
 \ge\lfloor q/2\rfloor\log2
  -q h\!\left(\min\left\{\frac\Delta{4q},\frac12\right\}\right).
\end{equation}
Here $\Delta$ is the complete state-dependent certificate from
Theorem~\ref{thm:state-dependent-clifford-entropy}, satisfying
\[
 \sqrt\Delta\le\eta+2\sqrt C+\sqrt\kappa
 \le\eta+(2\sqrt{q-1}+1)\sqrt\kappa.
\]
Consequently the original state satisfies
\begin{equation}\label{eq:clifford-one-way-distillation}
 D_{A\to B}(\omega)\ge
 \max\left\{0,\lfloor q/2\rfloor
  -\frac q{\log2}
   h\!\left(\min\left\{\frac\Delta{4q},\frac12\right\}\right)\right\}.
\end{equation}
Both parities of $q$ are covered.
\end{theorem}

\begin{proof}
Choose any purification $\psi_{ABE}$ of $\omega$ and leave $E$
inert.  The errors displayed in the theorem are exactly the
vector errors of this purification.  The proof of
Theorem~\ref{thm:state-dependent-clifford-entropy} therefore
constructs Alice's isometry
\[
 V=2^{-q/2}\sum_{x\in\{0,1\}^q}|x\rangle\otimes W_x^*,
 \qquad W_x=A_1^{x_1}\cdots A_q^{x_q},
\]
and the pure state $\xi=(V\otimes I_{BE})\psi$, with
$\delta_a=\|(L_a-B_a)\xi\|^2$ and $\Delta=\sum_a\delta_a$.
These quantities depend only on $\omega$ and the observables,
so the choice of purification does not affect the certificate.

Put $m=\lfloor q/2\rfloor$.  The first $2m$ exact regular
Clifford generators give a unital representation of the full
matrix algebra $M_d$, $d=2^m$.  A finite-dimensional representation
of $M_d$ is a sum of copies of its defining representation.
Thus a unitary
\[
 U:H_0\otimes H_A\longrightarrow H_Q\otimes H_K,
 \qquad \dim H_Q=d,
\]
can be chosen so that
$UL_aU^*=\gamma_a\otimes I_K$ for $a\le2m$, where
$\gamma_1,\ldots,\gamma_{2m}$ are the standard Clifford
matrices on $H_Q$.  This unitary is obtained by forming the
matrix units in the Clifford algebra, choosing an orthonormal
basis of the range of the first diagonal matrix unit, and
applying the remaining column matrix units to that basis.
In particular the required decomposition is a finite explicit
linear-algebra construction.  Define
\begin{equation}\label{eq:explicit-clifford-local-channel}
 \mathcal C_A(X)=\operatorname{Tr}_K(UVXV^*U^*).
\end{equation}
This map is completely positive and trace preserving.

After applying $U$, keep the same symbol $\xi$ for the pure state
on $QKBE$, and write $\tau_{QKE}=\operatorname{Tr}_B|\xi\rangle
\langle\xi|$.
For $a\le2m$, the vectors $(\gamma_a\otimes I)\xi$ and
$B_a\xi$ purify respectively
$(\gamma_a\otimes I_{KE})\tau(\gamma_a\otimes I_{KE})$
and $\tau$, with real overlap $1-\delta_a/2$.
The binary-entropy argument in the preceding theorem therefore
bounds the original binary Holevo information by
$h(\min\{\delta_a/4,1/2\})$.

Apply the commuting Clifford conjugation twirls only for the
first $2m$ generators.  Their full product is the trace-preserving
conditional expectation onto the commutant of $M_d\otimes I_{KE}$.
Its endpoint is exactly
\[
 \frac{I_Q}{d}\otimes\tau_{KE}.
\]
The previous twirls commute with the current conjugation, so
data processing bounds each entropy increment by its original
binary cost.  Hence
\begin{equation}\label{eq:conditional-clifford-entropy-cost}
 \log d+S(\tau_{KE})-S(\tau_{QKE})
 \le\sum_{a=1}^{2m}h(\min\{\delta_a/4,1/2\})
 \le q h(\min\{\Delta/(4q),1/2\}).
\end{equation}
For the last inequality, when $q$ is odd add one zero summand,
apply concavity of the capped binary entropy to $q$ numbers,
and use monotonicity together with
$\sum_{a\le2m}\delta_a\le\Delta$.
This is the only parity adjustment required.

Let $\sigma_{QB}=\operatorname{Tr}_{KE}|\xi\rangle\langle\xi|$.
Purity on $QKBE$ gives
\[
 S(\tau_{QKE})=S(\sigma_B),\qquad
 S(\tau_{KE})=S(\sigma_{QB}).
\]
Substituting into \eqref{eq:conditional-clifford-entropy-cost}
proves \eqref{eq:clifford-coherent-information}.
The state $\sigma$ is exactly
$(\mathcal C_A\otimes\operatorname{id})(\omega)$.
Alice can apply $\mathcal C_A$ independently to each copy of
$\omega$, after which the hashing inequality gives the rate in
\eqref{eq:clifford-one-way-distillation}.
All classical communication in that distillation proceeds from
Alice to Bob.  The discarded space $K$ contributes no constant
to the bound.
\end{proof}

\section{Transporting relations on the original state}
\label{sec:state-relator-transport}

All Hilbert spaces in this section are finite dimensional.  We use a
unit vector $\psi\in H_A\otimes H_B\otimes H_E$, where $E$ is an inert
purifying system.  Operators assigned to Alice or Bob act as the
identity on the other systems.  The environment is retained throughout.

Let $\mathcal S$ be a finite alphabet.  Assign a unitary $U_s$ on
Alice's space and a unitary $V_s$ on Bob's space to every
$s\in\mathcal S$.  Extend $U$ multiplicatively to the free group.
For a word $w=s_1^{e_1}\cdots s_k^{e_k}$, define its reversed Bob
operator by
\[
 V^{\rm rev}(w)=V_{s_k}^{e_k}\cdots V_{s_1}^{e_1}.
\]
This is an antihomomorphism.  Put
\[
 c=\max_{s\in\mathcal S}\|(U_s-V_s)\psi\|.
\]
Since Alice's and Bob's operators commute,
\[
 U_s^*-V_s^*=-U_s^*V_s^*(U_s-V_s).
\]
Thus the same consistency estimate holds for inverse letters.

\begin{lemma}\label{lem:state-word-transport}
For every word $w$ of length $k$,
\begin{equation}\label{eq:state-word-mirror}
 \|(U(w)-V^{\rm rev}(w))\psi\|\le kc.
\end{equation}
Consequently every Alice operator $D$ satisfies
\begin{equation}\label{eq:state-right-transport}
 \|D U(w)\psi\|\le \|D\psi\|+k c\|D\|_\infty.
\end{equation}
\end{lemma}

\begin{proof}
Move the rightmost Alice letter to Bob using its consistency estimate,
commute it past the remaining Alice letters, and continue.  Each
replacement has unitary factors on its left and costs at most $c$.
This proves \eqref{eq:state-word-mirror}.  For the second assertion,
replace $U(w)\psi$ by $V^{\rm rev}(w)\psi$.  The latter unitary commutes
with $D$, so $\|D V^{\rm rev}(w)\psi\|=\|D\psi\|$.
\end{proof}

Let $\langle\mathcal S\mid\mathcal R\rangle$ be a fixed finite
presentation.  We may enlarge the finite list $\mathcal R$ by inverse
and cyclically conjugate relators.  Let $\ell$ be their maximum length,
and suppose
\[
 \|(U(r)-I)\psi\|\le\eta\qquad(r\in\mathcal R).
\]
An elementary relation substitution replaces a subword $b$ by
$a^{-1}c^{-1}$ when $abc$ is a defining relator; free cancellation
costs no error.

\begin{proposition}\label{prop:state-dependent-relation-area}
Suppose a word $w$ of length $L$ has a derivation to the empty word
using at most $a$ elementary relation substitutions and free reductions.
Then
\begin{equation}\label{eq:state-relation-area}
 \|(U(w)-I)\psi\|
 \le a\{\eta+2(\ell+L+\ell a)c\}.
\end{equation}
More generally, if a chosen derivation also uses free expansions and
has maximum intermediate length $M$, the upper bound is
$a\{\eta+2(\ell+M)c\}$.

In particular, an isoperimetric estimate $a\le A L^s$, with fixed
$A>0$ and $s\ge1$, gives
\[
 \|(U(w)-I)\psi\|\le C(1+L)^{2s}\max\{\eta,c\},
\]
where $C$ depends only on $A,s$ and the presentation.
\end{proposition}

\begin{proof}
During a derivation without free expansions, each substitution
increases word length by at most $\ell$.  Therefore every intermediate
word has length at most $L+\ell a$.
For one substitution $u b v\longmapsto u a^{-1}c^{-1}v$,
the difference of its evaluated words is
\[
 U(u)U(a)^*\bigl(U(abc)-I\bigr)U(c)^*U(v).
\]
The initial factors are unitary, the middle difference has operator
norm at most two, and the last word has length at most
$\ell+L+\ell a$.  Lemma~\ref{lem:state-word-transport} bounds this
difference on $\psi$ by the corresponding summand in
\eqref{eq:state-relation-area}.  Sum over the substitutions.
Free cancellation or expansion changes no evaluated operator.
The version with $M$ follows in the same way.  Substituting the area
bound proves the final assertion.
\end{proof}

\begin{theorem}[Linear transfer from a diagram]\label{thm:walk}
With the same consistency and relator hypotheses, let $w$ bound a van Kampen diagram of area $a$ and perimeter $L$. Then
\[
 \|(U(w)-I)\psi\|\le a\eta+(L+\ell a)c .
\]
In particular a polynomial area bound of exponent $s\ge1$ gives the same exponent in the state-dependent error.
\end{theorem}
\begin{proof}
The cost of moving to the next face can be charged to a single tree traversal. In the free group we can write
\[
 w=t_0 r_1 t_1 r_2\cdots r_a t_a,\qquad
 t_0t_1\cdots t_a=1,\qquad \sum_{i=0}^a |t_i|\le L+\ell a ,
\]
where the $r_i$ are cyclic conjugates of defining relators or their inverses. To see this, thicken the planar diagram slightly at cut vertices and along bridges, with the boundary basepoint fixed. Remove a small open disk inside each face. Map the punctured disk to the labelled one-skeleton by radial retraction within each punctured face and collapse the thickening. Choose a spanning tree of the one-skeleton rooted at the basepoint and connect each inner circle to a corner of its face by a radial arc. The arcs map to vertices. Read around a thin neighborhood of the resulting tree and the inner circles, starting at the root. This based loop is homotopic to the outer boundary in the punctured disk. Each circle is read once and each tree edge twice, in opposite directions. Omitting the circles leaves a closed walk on a tree. Twice the number of edges in the entire diagram is at most $L+\ell a$, counting bridges twice on the exterior. This also proves the formula for diagrams with spurs or repeated corners.

Put $D(t)=U(t)V^{\rm rev}(t)^*$. It is a representation of the free group by cross-party commutation, and $\|(D(t)-I)\psi\|\le |t|c$ by Lemma~\ref{lem:state-word-transport}. The decisive identity is
\[
 U(w)=D(t_0)U(r_1)D(t_1)\cdots U(r_a)D(t_a).
\]
Indeed all Bob factors commute past the Alice factors and multiply to the identity. Telescope on $\psi$ from the right. Every prefix is unitary, so each error is measured on the original vector. Summing proves the estimate.
\end{proof}

\section{From a game strategy to relations on its original state}
\label{sec:game-original-state-relations}

\begin{lemma}\label{lem:linear-game-original-state}
Fix a finite binary linear-system game whose tested incidences
all have positive probability.  Every finite-dimensional mixed
strategy with failure at most $\varepsilon$ has a local projective
dilation and exact Hermitian involutions $A_i,B_i$ for the variables
such that, on a purification $\psi$ with an inert environment,
\[
 \|(A_i-B_i)\psi\|\leq C\sqrt\varepsilon.
\]
Assign the distinguished solution-group sign to $-I$ on both
sides.  Every defining solution-group relator then has vector
error at most $C\sqrt\varepsilon$ on each side.  The constant
depends only on the fixed game.  These operations append only
local pure ancillas and do not change any entanglement resource.
\end{lemma}

\begin{proof}
Replace an invalid Alice output by one fixed valid assignment for
her equation.  This cannot lower the acceptance probability,
because an invalid assignment was always rejected.
A common finite local Naimark dilation makes all measurements
projective on enlarged local spaces with pure local ancillas.
For each equation $r$, Alice's jointly measured variable reflections
$A_{r,i}$ commute and their product is its prescribed parity.
Let $B_i$ be Bob's variable reflection.  If $p_*>0$ is the least
tested incidence probability, the failure on each incidence is
at most $\varepsilon/p_*$.  Therefore
\[
 \|(A_{r,i}-B_i)\psi\|^2\leq4\varepsilon/p_*.
\]
Choose one context $r_i$ for each variable and set
$A_i=A_{r_i,i}$, with $c=2\sqrt{\varepsilon/p_*}$.

For a word of length $l$ all of whose variables occur in one
equation $r$, the chosen Alice word and that context's Alice
word each differ from the same reversed Bob word by at most
$lc$.  This follows by moving the rightmost Alice letter to
Bob and continuing, since operators on different parties
commute.  The two Alice words consequently differ on $\psi$
by at most $2lc$.  A row-parity word or a row-commutator word
is exact in its own context, so this bounds its error for the
chosen Alice variables.  A Bob word differs from the reversed
context word by at most $lc$, proving the Bob estimate as well.
Squares are exact, and the assigned central sign is scalar.
The finite maximum of these word lengths supplies $C$.
The environment has never been acted upon.
\end{proof}

\begin{lemma}[One use certifies unassisted capacity]
\label{lem:reference-preprocessing-capacity}
Let $\mathcal N:\mathcal B(H_A)\to\mathcal B(H_B)$ be a
finite-dimensional memoryless quantum channel.  Suppose Alice
locally prepares $\rho_{RA}$, sends $A$ through one use of
$\mathcal N$, and applies a channel $\mathcal T$ to her retained
reference.  If the resulting state $\sigma_{QB}$ has coherent
information at least $L$ nats, then
\[
                         Q(\mathcal N)\geq\max\{0,L/\log2\}.
\]
The preparation uses no initially shared entanglement.
\end{lemma}

\begin{proof}
The reference operation commutes with the channel use, so
\[
 \sigma=(\operatorname{id}_Q\otimes\mathcal N)(\theta_{QA}),
 \qquad \theta=(\mathcal T\otimes\operatorname{id}_A)(\rho).
\]
Choose a pure decomposition
$\theta=\sum_s p_s|\phi_s\rangle\langle\phi_s|$ and put
$\sigma_s=(\operatorname{id}\otimes\mathcal N)
(|\phi_s\rangle\langle\phi_s|)$.
Concavity of conditional entropy makes coherent information
convex, so
\[
 L\leq I(Q\rangle B)_\sigma
                 \leq\sum_s p_s I(Q\rangle B)_{\sigma_s}.
\]
Some pure component attains at least $L$.  Its reference $Q$
purifies its channel input, and the direct quantum coding theorem
\cite[Theorem~5 and Proposition~7]{DevetakCapacity} achieves that
coherent information divided by $\log2$ as an unassisted rate.
Nonnegativity gives the displayed conclusion.
\end{proof}

\section{An amenable Clifford extension with an approximation-preserving game embedding}
\label{sec:houghton-clifford}

Let $X=\{1,2,3\}\times\mathbb N_0$ and $o=(1,0)$.
All permutations below act on the left, so the rightmost factor
acts first.  Let $H_3$ be Houghton's group of eventual translations
of these three rays, and put $E=H_3\rtimes S_3$, where $S_3$
permutes the rays.  Write $r$ for the exchange of rays $1,2$ and
$s$ for the exchange of rays $2,3$.  Define
\[
 g(1,k)=(1,k+1),\qquad
 g(2,0)=(1,0),\qquad
 g(2,k+1)=(2,k),
\]
and let $g$ fix the third ray.  Put $h=sgs$ and $t=gr$.
The permutations $r,s,t$ are involutions.  Explicitly, $t$ exchanges
$(1,k+1)$ with $(2,k)$, fixes $(1,0)$, and fixes the third ray.
Consequently
\begin{equation}\label{eq:houghton-reflection-braids}
 r^2=s^2=t^2=1,\qquad (rs)^3=(st)^3=1.
\end{equation}
For example, $ts$ cycles $(1,k+1),(2,k),(3,k)$ and fixes $o$.

We use $a^w=w^{-1}aw$ and $[u,v]=uvu^{-1}v^{-1}$.
In these conventions the finite presentation of $H_3$ due to
Johnson, as recorded in \cite[Theorem~2.8]{LeeHoughton}, is
\begin{equation}\label{eq:houghton-three-presentation}
 \left\langle g,h,a:\quad
 a^2=1,\quad (aa^g)^3=1,\quad [a,a^{g^2}]=1,
 \quad [g,h]=a,\quad a^{g^{-1}}=a^{h^{-1}}
 \right\rangle.
\end{equation}
Here $a$ exchanges $(1,0)$ and $(1,1)$.
The passage from the cited right action to the present left action
replaces each geometric translation by its inverse and preserves
the displayed abstract presentation.

\begin{lemma}\label{lem:extended-houghton-involutions}
The group $E$ has a finite homogeneous linear-plus-conjugacy
presentation.  The generators can all be chosen to be involutions.
Each additional relation is either a product of pairwise commuting
involutions equal to $1$, or a conjugacy relation $uvu=w$ among
involutory generators.
\end{lemma}

\begin{proof}
First take $r,s,t$ with \eqref{eq:houghton-reflection-braids}, set
$g=tr$, $h=sgs$, and impose the remaining relations in
\eqref{eq:houghton-three-presentation} after defining $a=[g,h]$.
This presents $E$.  To verify the assertion, the braid relations
give
\[
 sgs=h,\qquad shs=g,\qquad rgr=g^{-1},\qquad
 rhr=g^{-1}h.
\]
For the last identity, its left side is $rst rsr$, whereas its
right side is $rtst rs$; cancelling the initial $r$ reduces their
equality to the two braid relations $rsr=srs$ and $tst=sts$.
Thus $\langle g,h\rangle$ is normal, with exactly the specified
$S_3$ action.  The presentation of $H_3$ gives a homomorphism
$H_3\rtimes S_3$ onto this presented group.  The geometric
permutations give the inverse homomorphism, as both composites
fix $g,h,r,s$ and $t=gr$.

Here is a finite conversion to the required relation form.
A conjugate of an involution by a fixed word in involutions may
be named by a finite chain of conjugacy relations.  Equalities of
two such conjugates are imposed by giving them the same final
name.  For involutions $b,c$, the relation $(bc)^3=1$ is
equivalent to $bcb=cbc$, so it also uses two such chains.
Commutation may be imposed as $bcb=c$.

The only relation in the preceding presentation which does not
already have this form is $a=[g,h]$.  Put $v=gh$ and name the
involution $u=vsv^{-1}$ by a conjugacy chain.  Since $s$ exchanges
$g$ and $h$,
\[
 us=gh\,s\,h^{-1}g^{-1}s=ghg^{-1}h^{-1}=[g,h].
\]
Replace $a=[g,h]$ and $a^2=1$ by the single linear relation
$usa=1$, with its commuting relations.  This is equivalent:
the product of the two involutions $u,s$ is an involution
precisely when they commute.  Every other new generator merely
names a conjugate or a commuting product, so it introduces no
further quotient.  This is a finite sequence of Tietze
transformations and has the claimed form.
\end{proof}

\subsection{The point stabilizer and the Clifford extension}

Let $d:X\to X\setminus\{o\}$ shift the first ray by one and
fix the other rays.  Conjugation through this bijection, followed
by fixing $o$, identifies $E$ with its point stabilizer $E_o$.
It preserves the defining eventual translations and ray
permutations in both directions.  On the three generators it gives
\begin{equation}\label{eq:houghton-point-stabilizer}
 \iota(r)=t,\qquad \iota(s)=s,\qquad
 \iota(t)=k:=a t r t.
\end{equation}
Indeed $trt$ exchanges $(1,0)$ with $(1,1)$ and also exchanges
$(1,j+2)$ with $(2,j)$ for every $j\ge0$; multiplying by $a$
removes its first transposition.  In particular $a$ and $trt$
commute, and $k$ is an involution.  It can be named by a conjugacy
chain for $trt$ and one linear relation for its product with $a$.
The stabilizer $E_o$ is generated by $s,t,k$.

Let $C(X)$ be the group with a central involution $j$ and
involutions $x_z$, $z\in X$, with
\begin{equation}\label{eq:houghton-clifford-relations}
 x_zx_w=jx_wx_z\quad(z\ne w).
\end{equation}
Permuting the labels defines an action of $E$ on $C(X)$.
Every element of $C(X)$ has a unique normal form
$j^e x_{z_1}\cdots x_{z_l}$ with distinct labels in a fixed
order.  One way to verify uniqueness is to use the group law on
$\mathbb F_2\times\mathbb F_2^{(X)}$ whose central cocycle counts
inversions between the two finite supports.  Thus $j\ne1$ and
$C(X)$ is locally finite.

\begin{theorem}\label{thm:houghton-clifford-amenable-presentation}
The group
\[
 D=C(X)\rtimes E
\]
is finitely presented and elementary amenable.  As a group over
the central involution $j$, it has a finite linear-plus-conjugacy
presentation.  The involution $j$ is nontrivial, while every
finite-dimensional unitary representation of $D$ sends $j$ to
the identity.
\end{theorem}

\begin{proof}
Adjoin to the preceding presentation of $E$ a central involution
$j$ and one involution $x$, impose
\begin{equation}\label{eq:houghton-clifford-finite-presentation}
 [x,s]=[x,t]=[x,k]=1,\qquad
 x(rxr)x=j(rxr).
\end{equation}
This presents $D$.  Indeed $x$ commutes with the whole stabilizer
$E_o$, so $x_z=gxg^{-1}$ for $g(o)=z$ is well defined.
The action of $E$ is two-transitive because it contains every
finitely supported permutation of $X$.  Conjugating the last
relation by $E$ therefore gives
\eqref{eq:houghton-clifford-relations} for every distinct pair.
This constructs a homomorphism $C(X)\rtimes E$ to the presented
group.  The reverse homomorphism sends $x$ to $x_o$ and all
other generators to their stated values.  Both composites fix
the generators.  This also proves that the inclusion of $E$
and the central sign have not collapsed.

The added relations have the required form.  Name $y=rxr$ by
conjugacy, name $z=jy$ by a linear relation (since $j$ is central),
and impose $xyx=z$.  The three stabilizer commutations are
conjugacy relations.  All other auxiliary involutions already
belong to the presentation of $E$.

The group $H_3$ is locally finite-by-$\mathbb Z^2$ and $E$ is
its finite extension.  The normal subgroup $C(X)$ is locally
finite.  Closure under extensions proves elementary amenability.

Finally, in a finite-dimensional unitary representation, the
negative eigenspace of the central $j$ is invariant.  If it had
positive dimension $p$, the restrictions of any $q$ different
$x_z$ would be pairwise anticommuting Hermitian involutions.
For even $q$ they generate a unital representation of
$M_{2^{q/2}}(\mathbb C)$, so $p\ge2^{q/2}$.  Arbitrarily large
even $q$ make this impossible.  Thus the negative eigenspace
vanishes.
\end{proof}

\subsection{Finite approximations and the game}

\begin{lemma}\label{lem:amenable-central-sign-approximants}
Let $G$ be a finitely presented amenable group with a nontrivial
central involution $j$.  If its chosen generators are involutions,
there are finite-dimensional unitary approximate representations
in which every generator is an exact Hermitian involution,
$j$ is exactly $-I$, and all defining relation errors tend to zero
in normalized Hilbert--Schmidt norm.
\end{lemma}

\begin{proof}
Put $Q=G/\langle j\rangle$ and choose a section $\sigma:Q\to G$.
The multiplication cocycle of this section takes values in
$\{1,j\}$; replace $j$ by $-1$ to obtain the corresponding
projective regular representation on $\ell^2(Q)$.
Each involutory generator of $G$ acts as a signed involutive
permutation, and $j$ acts as $-I$.

Take a F\o lner sequence of finite subsets $F\subset Q$.
On $\ell^2(F)$ retain each generator's action wherever both
endpoints lie in $F$.  The retained pieces consist of complete
one- or two-element orbits of that involution and carry their
original signs.  On the remaining basis vectors assign $+1$.
This defines an exact Hermitian involution.  Assign $j=-I$.
For every fixed defining relator, the resulting product agrees
with the identity on every basis vector whose entire relator
path remains in $F$.  The proportion of other vectors tends to
zero by the F\o lner property for its finitely many prefixes.
The squared normalized Hilbert--Schmidt error is at most four
times that proportion.  The finite relation list gives the
assertion simultaneously for all relators.
\end{proof}

\begin{corollary}\label{cor:houghton-nonvacuous-fixed-game}
There is one finite linear-system game $\mathcal H$ with
finite-dimensional quantum value one, whose solution group
contains $D$ by a homomorphism preserving $j$ and finite
approximate representations.  The game has no perfect
finite-dimensional strategy and no perfect spatial
tensor-product strategy.
\end{corollary}

\begin{proof}
Apply \cite[Proposition~4.2]{SlofstraNonclosed} to the exact
linear-plus-conjugacy presentation just constructed.  This gives
an $fa^*$-embedding over $\mathbb Z_2$ into a solution group
$\Gamma$, with $j$ sent to $J_\Gamma$.
The proof and Remark~4.5 of that proposition explicitly extend
every $p$-dimensional $\delta$-representation to a
$4p$-dimensional $C\delta$-representation whose restriction is
four copies of the original.  In particular the approximants
from Lemma~\ref{lem:amenable-central-sign-approximants} retain
$J_\Gamma=-I$ exactly.  The approximation criterion for linear
system games in \cite[Proposition~3.4]{SlofstraNonclosed}
therefore gives finite-dimensional quantum value one.

Every finite-dimensional exact representation of $\Gamma$
restricts to one of $D$ and hence sends $J_\Gamma$ to $I$.
The exact solution-group criterion excludes a perfect
finite-dimensional strategy; its spatial version excludes a
perfect spatial strategy as well.  These are the criteria
recalled in \cite[Theorem~3.2]{SlofstraNonclosed}.
No approximation-preservation property of the universal
embedding theorem is used here.
\end{proof}

\section{Clifford generators on affine configurations}
\label{sec:configuration-clifford-game}

We use the Houghton group $E=H_3\rtimes S_3$, its involutory
generators $r,s,t$, and its point-stabilizer presentation from
Section~\ref{sec:houghton-clifford}.  Write
$X=\{1,2,3\}\times\mathbb N_0$, identify the first points of the
first ray with $0,1,2,\ldots$, and put
$V=\mathbb F_2^{(X)}$.  All vectors in $V$ have finite support.
Let $\operatorname{GL}_{\mathrm{fin}}(V)$ be the union of the
general linear groups on finite coordinate subspaces, acting
as the identity on the remaining coordinates.  Define the
concrete groups
\[
 L=\langle\operatorname{GL}_{\mathrm{fin}}(V),E\rangle
       \leq\operatorname{GL}(V),\qquad
 A=V\rtimes L.
\]
Here $E$ acts by permuting coordinates.  This is the affine
configuration action used by Douglas and Mghirbi
\cite[Sections~3--5 and~7.1]{DouglasMghirbiConfiguration},
with the harmless finite ray-permutation extension included
so that all presenting generators may be involutions.

Let $C(V)$ have a central involution $j$ and involutions $z_v$,
one for each $v\in V$, subject to
\[
             z_vz_w=jz_wz_v\qquad(v\ne w).
\]
The normal-form argument for $C(X)$ applies to this label set
as well.  In particular $j\ne1$, and $C(V)$ is locally finite.
Every affine permutation of $V$ permutes its presenting
involutions and defines an honest automorphism.  Put
\begin{equation}\label{eq:configuration-clifford-group}
                         G=C(V)\rtimes A.
\end{equation}

\begin{theorem}\label{thm:configuration-clifford-lpc}
The group $G$ is finitely presented and elementary amenable.
As a group over $j$, it has a finite linear-plus-conjugacy
presentation with involutory generators.  The central sign
$j$ is nontrivial, but every finite-dimensional unitary
representation sends it to the identity.  There are finite
unitary approximate representations whose generator images
are Hermitian involutions, whose image of $j$ is exactly
$-I$, and whose defining relation errors tend to zero.
\end{theorem}

\begin{proof}
We specify a finite presentation by finitely many orbits of
explicit relations, and then check its relation form.
Let $d_{ij}$, for distinct $i,j\in X$, denote the elementary
transvection sending $e_j$ to $e_j+e_i$, and let $b_i$ denote
translation by $e_i$.  Let $\sigma_{ij}\in E$ be the finite
coordinate transposition.  Start with the following indexed
relations, together with the action of $E$ by relabeling:
\begin{align}
 d_{ij}^2&=1,
 & [d_{ij},d_{kl}]&=1 &&(i\ne l,\ j\ne k),
                                      \label{eq:configuration-linear-1}\\
 [d_{ij},d_{jk}]&=d_{ik}
                 &&(i,j,k\text{ distinct}),
 &d_{ij}d_{ji}d_{ij}&=\sigma_{ij},
                                      \label{eq:configuration-linear-2}\\
 b_i^2&=1,&[b_i,b_j]&=1,
                                      \label{eq:configuration-translation}\\
 d_{ij}b_jd_{ij}&=b_ib_j,
 &d_{ij}b_kd_{ij}&=b_k &&(k\ne j).
                                      \label{eq:configuration-affine}
\end{align}
Each relation uses at most four coordinates.  Since $E$
contains every finite permutation, there are finitely many
orbits of these relations.  Their generator labels have just
two orbits: ordered pairs $(i,j)$ with $i\ne j$, and single
coordinates $i$.

Here is the finite implementation of that assertion.  Adjoin
only $d=d_{10}$ and $b=b_0$ to a finite presentation of $E$.
Require $d$ to commute with a finite generating set of the
pointwise stabilizer of $\{0,1\}$, and $b$ to commute with a
finite generating set of the stabilizer of $0$.  A conjugate
of either new symbol then depends only on its ordered label.
For every equality pattern in
\eqref{eq:configuration-linear-1}--\eqref{eq:configuration-affine},
impose the corresponding relation on a representative using
coordinates among $0,1,2,3$.  Every other indexed relation is
its conjugate by $E$.  Conversely, the concrete affine action
satisfies these finite relations.

For clarity we verify that the resulting presentation has
no extra kernel.  Fix a finite coordinate set $D$ of size $m$
and order its coordinates.  Let $U_D$ be generated by the
$d_{ij}$ with $i<j$.  The last-column subgroup is elementary
abelian of order at most $2^{m-1}$ and is normalized by the
positive-root subgroup on the other $m-1$ coordinates.
Induction gives $|U_D|\leq2^{m(m-1)/2}$.  Its concrete image
is the upper unitriangular group of that order, so this map
is an isomorphism.

The coordinate permutations $W_D=\operatorname{Sym}(D)$
already form their exact group inside $E$, and
\eqref{eq:configuration-linear-2} places them in the subgroup
generated by the $d_{ij}$ on $D$.  The usual elementary
elimination can be checked here by the following short
double-coset argument.  A positive-root word is
$d_{i,i+1}^{\epsilon}u_0$, where $u_0$ belongs to the subgroup
with zero $(i,i+1)$ entry.  The adjacent permutation
$\sigma_i$ normalizes that subgroup.  For $w\in W_D$, put
$k=w(i)$ and $l=w(i+1)$.  If $k<l$, then
\[
          wd_{i,i+1}\sigma_i=d_{kl}w\sigma_i\in U_DW_D.
\]
If $k>l$, use
$d_{kl}\sigma_{kl}=d_{lk}d_{kl}$ to obtain
\[
          wd_{i,i+1}\sigma_i=d_{lk}w d_{i,i+1}
                                      \in U_DW_DU_D.
\]
Thus $U_DW_DU_D$ is closed under all its generators and
equals the entire subgroup on $D$.  If $u_1wu_2$ acts
trivially on $\mathbb F_2^D$, the permutation matrix of $w$
is upper unitriangular, forcing $w=1$; injectivity on $U_D$
then gives $u_1u_2=1$.  The subgroup is therefore exactly
$\operatorname{GL}(\mathbb F_2^D)$.

Taking the union over $D$ gives the exact finitary general
linear group.  Any product of it with $E$ can be written
$\ell h$.  If its concrete action is trivial, then
$h\in E\cap\operatorname{GL}_{\mathrm{fin}}(V)
=\operatorname{FSym}(X)$.  The transposition relation in
\eqref{eq:configuration-linear-2} identifies that same
permutation inside the finitary linear group, so $\ell h=1$
already in the presentation.  Finally the $b_i$ generate an
elementary abelian normal subgroup which maps isomorphically
onto $V$.  Evaluating an affine map at zero proves that the
full presentation is exactly $A$.

We now verify the involutory linear-plus-conjugacy form.
The point stabilizers used above have involutory generating
sets.  If $r_k$ exchanges $(1,l+k)$ with $(2,l)$, fixes the
first $k$ points of ray~1, and fixes ray~3, then the
stabilizer of $0,\ldots,k-1$ is generated by
$s,r_k,r_{k+1}$.  We have $r_0=r$, $r_1=t$ and
$r_2=a trt$ as before.  To name $r_3$, put
$a_1=gag^{-1}$ and $a_{02}=aa_1a$, where $g=tr$.
The involution $gtg^{-1}$ exchanges $0$ and $2$, fixes $1$,
and exchanges the two ray tails with offset three.  Hence
\[
                   r_3=a_{02}(gtg^{-1}).
\]
The two factors commute.  Thus all stabilizer generators
needed for the two label orbits are named by conjugacy
chains and commuting-product relations.  This determines a word for each generator.

All selected indexed symbols are conjugates of $d$ or $b$
by fixed words in the involutions of $E$, so they can be
named by finite conjugacy chains.  A commutator relation
among involutions is a conjugacy relation.  The chain
relation $[u,v]=w$ in
\eqref{eq:configuration-linear-2} has $[v,w]=1$ by
\eqref{eq:configuration-linear-1}; name $z=wv$ by a linear
relation and write $uvu=z$.  The permutation identification
is already a conjugacy relation.  The only nontrivial
affine product is $b_ib_j$, whose factors commute and can
likewise be named by a linear relation.  Therefore every
relation of the finite presentation has the required form.

The affine group acts doubly transitively on $V$: translate
one vector to zero and carry the nonzero difference to any
chosen basis vector by a finitary linear map.  Its stabilizer
of zero is $L$, generated by $r,s,t,d$.  Adjoin a central
involution $j$ and one involution $z=z_0$, require
\[
             [z,r]=[z,s]=[z,t]=[z,d]=1,
             \qquad z(bzb)z=j(bzb).
\]
Stabilizer commutation makes every affine conjugate $z_v$
well defined; double transitivity propagates the last
relation to every distinct pair.  The two evident inverse
homomorphisms identify this presentation with $C(V)\rtimes A$.
As before, naming $y=bzb$ and $w=jy$ turns its final relation
into a linear relation followed by the conjugacy $zyz=w$.
Centrality of $j$ is imposed against the finite generator
set.  This proves the exact claimed presentation over $j$.

The subgroup $\operatorname{GL}_{\mathrm{fin}}(V)$ is locally
finite, normal in $L$, and its quotient in $L$ is a quotient
of $E$.  All groups in the successive extensions by $V$ and
$C(V)$ are elementary amenable.  The finite-dimensional
representation obstruction follows by taking arbitrarily
many Clifford generators on the negative $j$ eigenspace.
Finally Lemma~\ref{lem:amenable-central-sign-approximants}
constructs the stated signed finite models with $j=-I$.
\end{proof}

\subsection{Quantitative transport of pairs}

Let $p=g$ and $q=h$ denote the two Houghton translations.
Fix the finite presentation of $G$ just described.  Enlarging
it by finitely many names or redundant relations changes
all area estimates below by a fixed constant only.  We may
therefore use the prototype stabilizer commutations, affine
relations on the first three coordinates, and
$[z,bzb]=j$ directly.  Write $\delta_H$ for the Dehn function
of Johnson's presentation of $H_3$ in $p,q$ after eliminating
its finite transposition generator.

\begin{lemma}\label{lem:configuration-clifford-pair-area}
For every integer $N\geq1$, the group $G$ contains a family
of $2^N$ involutions $z_v$, indexed by the vectors supported
on the first $N$ coordinates of ray~1, with representing
words of length at most $C N^2$.  Every pair relation
\[
                        [z_v,z_w]j^{-1}=1\qquad(v\ne w)
\]
has area at most
\begin{equation}\label{eq:configuration-clifford-area}
                       C N^2\bigl(\delta_H(CN)+N\bigr).
\end{equation}
The constant depends only on the fixed presentation.
\end{lemma}

\begin{proof}
We give the transport argument, which is the local filling
construction of \cite[Sections~4--5]{DouglasMghirbiConfiguration}
applied to the central pair relation.  The modifications
introduced by the central sign are made explicit below.

An adjacent finite transposition at positions $i,i+1$ is
$p^i a p^{-i}$.  Telescoping consecutive powers of $p$
expresses any transposition of points among the first $N$
in length $O(N)$.  A permutation moving at most $k$ points
is a product of at most $k-1$ transpositions.  In particular
any specified ordered tuple of at most three distinct
coordinates has a transporter of length $O(N)$, supported
on at most six points.

Choose one such transporter $U_i$ for coordinate $0$ to $i$,
and $U_{ij}$ for the ordered pair $(0,1)$ to $(j,i)$.
Set $b_i=U_i bU_i^{-1}$ and
$d_{ij}=U_{ij}dU_{ij}^{-1}$ as words.
If two chosen transporters agree on the one or two labels
of a prototype, their quotient lies in $H_3$, fixes those
labels and moves only a bounded number of points.  Deleting
the fixed labels identifies their stabilizer within $H_3$
with $H_3$.
The adjacent-transposition construction in that stabilizer
expresses the quotient by $O(N)$ stabilizer generators,
each a word of bounded length in $p,q$.  Its equality with
the original transporter quotient is a null word of length
$O(N)$ in $H_3$.  Filling that equality, commuting the
prototype across the stabilizer word, and filling the
inverse equality costs
\[
                         O\bigl(\delta_H(CN)+N\bigr).
\]
This bounds every change of transporter needed below.
The two fixed generators of each such Houghton stabilizer
are words in the involutory stabilizer generators used in
the finite presentation.  Their prototype commutations
therefore have fixed finite derivations, and may be included
among the redundant relations stipulated above.

Conjugate the fixed prototype relations by a transporter
of the at most three labels involved.  Replacing its
conjugates by the chosen canonical ones costs a bounded
number of the preceding fillings.  Consequently each of
\[
 b_i^2=1,\quad [b_i,b_j]=1,\quad
 d_{ij}b_kd_{ij}=b_k\ (k\ne j),\quad
 d_{ij}b_jd_{ij}=b_ib_j
\]
has cost at most $M_N=C(\delta_H(CN)+N)$.
Moreover $z$ commutes with every $d_{ij}$ at cost $O(N)$:
it commutes with $d$ and with each letter of $U_{ij}$.
Conjugating $[z,bzb]=j$ by $U_i$, and using the commutation
of $z,j$ with its letters, gives
\[
                         [z,b_i z b_i]=j
\]
at cost $O(N)$.  This is precisely where the central
Clifford relation replaces the commuting-lamp relation.

For a binary configuration $v$ let $B_v$ be the increasing
product of the $b_i$ on its support.  It has length $O(N^2)$
in the fixed generators, and $z_v=B_vzB_v^{-1}$.
For two configurations, sort and cancel $B_v^{-1}B_w$ to
$B_{v+w}$ using $O(N^2)$ of the local fillings.  This reduces
their pair relation to $[z,B_{v+w}zB_{v+w}^{-1}]=j$.
Choose a coordinate $j_0$ in the nonempty support of $v+w$.
For each other supported coordinate $i$, conjugation by
$d_{i j_0}$ removes $i$ from that support.  After each such
conjugation, normalize the translation word into increasing
order, so it contains at most $N$ factors throughout.
Each step uses $O(N)$ affine and commuting relations, and
there are at most $N-1$ steps.  Their combined transporter
$D$ has length $O(N^2)$ and satisfies
\[
                        DB_{v+w}D^{-1}=b_{j_0}
\]
at total cost $O(N^2M_N)$.  Commuting $z$ and the central
$j$ across $D$ costs $O(N^2)$.  What remains is the preceding
single-coordinate relation $[z,b_{j_0}zb_{j_0}]=j$.
Every central sign is transported as the same $j$; the
normalization introduces no additional pair relation.
Adding these costs proves \eqref{eq:configuration-clifford-area}.
\end{proof}

For the following numerical exponent we use the polynomial
Dehn bound of Douglas and Mghirbi
\cite[Theorems~3.2--3.3]{DouglasMghirbiHoughton}:
\begin{equation}\label{eq:houghton-polynomial-input}
 \delta_H(n)\leq C_H n^{p_H},\qquad
          p_H=4+\log_2 107.
\end{equation}
This is the quantitative external input; the finite
presentation and approximation-preservation proofs above
do not depend on it.  Define
\[
                 \kappa=2+p_H=6+\log_2 107,
                 \qquad \beta=2\kappa<26.
\]
Lemma~\ref{lem:configuration-clifford-pair-area} then gives
area $O(N^\kappa)$.

\subsection{A nonvacuous fixed-game distillation bound}

\begin{theorem}\label{thm:configuration-clifford-window}
There is a finite two-player linear-system game $\mathcal C$
with finite-dimensional quantum value one and no perfect
spatial tensor-product strategy, and constants $C,c>0$,
with the following property.  For every integer $N\geq1$,
every finite-dimensional strategy with arbitrary mixed state
$\omega_{AB}$ and local POVMs whose failure probability is
$\varepsilon$ satisfies
\[
 \varepsilon\,2^N N^4
       \bigl(\delta_H(CN)+N\bigr)^2\leq c
 \quad\Longrightarrow\quad
 \min\{D_{A\to B}(\omega),D_{B\to A}(\omega)\}
                          \geq2^{N-2}.
\]
The same hypothesis produces an explicit deterministic
channel on Alice alone with output coherent information
at least $2^{N-2}\log2$, and also the corresponding channel
with the parties reversed.  This statement does not assume
the polynomial Dehn bound~\eqref{eq:houghton-polynomial-input}.
\end{theorem}

\begin{theorem}\label{thm:configuration-clifford-fixed-game}
There is a finite two-player linear-system game $\mathcal C$
with finite-dimensional quantum value one and no perfect
spatial tensor-product strategy, and constants
$c,\varepsilon_0>0$, such that every finite-dimensional
strategy with arbitrary mixed state $\omega_{AB}$ and local
POVMs winning with probability at least $1-\varepsilon$,
$0<\varepsilon\leq\varepsilon_0$, satisfies
\begin{equation}\label{eq:configuration-fixed-game-distillation}
 \min\{D_{A\to B}(\omega),D_{B\to A}(\omega)\}
       \geq\frac{c}{\varepsilon
              \bigl(\log_2(2+1/\varepsilon)\bigr)^\beta}.
\end{equation}
In particular, for every fixed $\alpha<1$ these two rates
are $\Omega(\varepsilon^{-\alpha})$.  The same lower bound
holds for entanglement cost, entanglement of formation and
the logarithm of either local dimension.

If such a shared state is produced by one unassisted use
of a memoryless quantum channel from a locally prepared
reference-input state, then its unassisted quantum capacity
has the lower bound in
\eqref{eq:configuration-fixed-game-distillation}.
No third party, postselection or initially shared
entanglement is used in this capacity implication.
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{thm:configuration-clifford-window}
and~\ref{thm:configuration-clifford-fixed-game}]
Apply Slofstra's restricted linear-plus-conjugacy embedding
\cite[Proposition~4.2 and Remark~4.5]{SlofstraNonclosed}
to Theorem~\ref{thm:configuration-clifford-lpc} over its
original central sign $j$.  This embeds $G$ into a solution
group with $j$ sent to its distinguished sign. The
signed approximate models extend to four copies with a
constant increase in error and retain the distinguished
sign $-I$.  The resulting linear-system game has quantum
value one by \cite[Proposition~3.4]{SlofstraNonclosed}.
Every exact finite representation kills the sign, and
\cite[Theorem~3.2]{SlofstraNonclosed} excludes a perfect
spatial strategy.  Thus the small-error assertion is
attained by finite-dimensional strategies for every
positive error.

We spell out the quantitative state transfer.  Purify a
given mixed strategy and make a common local projective
dilation.  For each variable choose one Alice context;
Bob's variable measurement supplies a fixed mirror.
The finitely many consistency tests give errors at most
$C\sqrt\varepsilon$ on the original purification.
Within one context the Alice observables commute and obey
its linear relation exactly.  Replacing its variable
observables by the chosen ones, using Bob's mirrors to
transport right suffixes, proves every solution-group
relator on the purification with error at most
$C\sqrt\varepsilon$.  The same replacement in the other
direction proves the Bob relators as well.  Set the
distinguished sign to $-I$ on both sides.  Restriction along
the fixed embedding changes these constants only by a
fixed factor, since every defining relation of $G$ has
a fixed finite derivation in the solution group.
The lift in \cite[Remark~4.5]{SlofstraNonclosed} sends each
original generator to a generator of the solution group.
Thus the chosen images of the original involutions are
exact Hermitian involutions; no word rounding is required.

For $q_N=2^N$, evaluate the words
$B_vzB_v^{-1}$ from
Lemma~\ref{lem:configuration-clifford-pair-area} on Alice.
They are exact Hermitian involutions, because they are
unitary conjugates of the chosen involution for $z$.
On Bob use the reversed words, which are likewise exact
Hermitian involutions.  Word transport gives each consistency
error at most $C N^2\sqrt\varepsilon$.

Put $R_N=N^2(\delta_H(CN)+N)$, increasing the fixed $C$ if
necessary.  The original-state relator-transport estimate
applied to a length-$O(N^2)$ pair word of area $O(R_N)$ gives
\[
                   \|\{A_v,A_w\}\psi\|
                             \leq C R_N\sqrt\varepsilon.
\]
Indeed Theorem~\ref{thm:walk} charges $O(R_N)$ faces and $O(N^2+R_N)$ traversed edges, each at cost $O(\sqrt\varepsilon)$.

The central sign is exactly $-I$; left multiplication by
the unitary $A_wA_v$ identifies the commutator error with
the anticommutator error.  No filtering is required.

Apply the state-dependent Clifford certificate and its
explicit coherent-information channel to these $q_N$
involutions.  Summing the squared pair errors and the
squared consistency errors gives
\[
 \eta^2\leq Cq_N^2 R_N^2\varepsilon,
 \qquad
 K\leq Cq_N N^4\varepsilon,
 \qquad
 \frac{\Delta}{4q_N}
                  \leq C_1q_N R_N^2\varepsilon.
\]
Here $K$ is the sum of squared consistency errors and
$\Delta$ is the regular-Clifford intertwining defect.
The explicit Alice channel, with Bob untouched, has
coherent information at least
\[
 \frac{q_N}{2}\log2
       -q_N h\!\left(\min\{C_1q_NR_N^2\varepsilon,1/2\}\right).
\]
The same assertion with the parties reversed follows
from the Bob relator estimates.  If
$C_1q_NR_N^2\varepsilon\leq1/64$, then
$h(1/64)<(\log2)/4$, so each coherent information is at
least $(q_N/4)\log2$.  One-way hashing therefore gives at
least $q_N/4$ Bell pairs in either direction from the
original mixed state.
Since $R_N^2=N^4(\delta_H(CN)+N)^2$, this proves
Theorem~\ref{thm:configuration-clifford-window} independently
of any quantitative estimate for $\delta_H$.

Now invoke the external polynomial input
\eqref{eq:houghton-polynomial-input}.  It gives
$R_N\leq C_2N^\kappa$, so, after replacing $C_1$ by a fixed
larger constant, the sufficient condition becomes
$C_1q_NN^\beta\varepsilon\leq1/64$ with $\beta=2\kappa$.

Put $M=\log_2(2+1/\varepsilon)$, choose
$0<c_0\leq\min\{1,1/(64C_1)\}$, and set
\[
             N=\left\lfloor\log_2
                   \frac{c_0}{\varepsilon M^\beta}\right\rfloor.
\]
For sufficiently small $\varepsilon$ this integer is at
least one, $N\leq M$, and
\[
 \frac{c_0}{2\varepsilon M^\beta}\leq q_N
                  \leq\frac{c_0}{\varepsilon M^\beta}.
\]
The required error threshold follows, and the rate is at
least $c_0/(8\varepsilon M^\beta)$.  The entanglement and
dimension consequences follow from their standard upper
bounds on distillable entanglement.

For the capacity statement use the deterministic Alice
channel just constructed.  It commutes with the single
physical channel use.  Decompose the resulting locally
prepared reference-input state into pure components.
Convexity of coherent information supplies one component
with the same lower bound; its reference purifies an
input to the physical channel.  The unassisted coding
theorem proves the asserted capacity bound.
\end{proof}

The construction and transport mechanism for affine
configuration labels are attributed above.  The central
Clifford extension, its involutory restricted game embedding,
and the resulting original-state distillation conclusion
are the additional statements proved here.  The exponent
$\beta$ records the quantitative external Dehn input and
the original-state transport; no optimality assertion for
the logarithmic factor is made.

\begin{theorem}[Stability of the distillation rate]\label{thm:fixed-ball}
Suppose measurements of a spatial density operator $\omega$ fail with probability at most $\varepsilon$ in $\mathcal C$. For every fixed $0\le t<1/2$ and all sufficiently small $\varepsilon>0$, every density operator $\sigma$ on the same spaces with $\|\sigma-\omega\|_1/2\le t$ satisfies
\[
 \min(D_{A\to B}(\sigma),D_{B\to A}(\sigma))
 \ge c_t/(\varepsilon L(\varepsilon)^\beta).
\]
In particular the logarithm of the Schmidt number, minimized over this entire ball, has the same lower bound. No measurements on $\sigma$ are assumed.
\end{theorem}
\begin{proof}
Compress both parties by local trace-preserving channels to finite subspaces, sending each discarded part to a fixed vector in the retained subspace. Trace-class approximation makes the re-embedded output on $\omega$ arbitrarily close to $\omega$, hence the compressed POVMs have failure at most $2\varepsilon$. This step only uses the separable supports of the reduced states. Apply the same channels to $\sigma$. The two compressed states have trace distance at most $t$.

The output $Q$ of the Clifford channel has $m=q_N/2$ qubits. For any fixed $\lambda>0$ the choice of $c_0$ in the preceding proof can be made small enough that the coherent information on the compressed $\omega$ is at least $(1-\lambda)m$ bits. This follows from $2h(C_1q_NR_N^2\cdot2\varepsilon)/\log 2\le\lambda$ and still gives $m\gg_\lambda 1/(\varepsilon L(\varepsilon)^\beta)$. Use the identical channel for the compressed $\sigma$. Winter's conditional entropy bound~\cite[Lemma 2]{Winter} costs at most
\[
 2tm+(1+t)h(t/(1+t))/\log 2
\]
bits, independent of the other dimension. Choose $\lambda<(1-2t)$ and apply hashing. All preprocessing is local, so the conclusion holds on the original state in each direction. A state in the closed convex hull of Schmidt rank at most $R$ retains this property after the local compressions. Its finite-dimensional output has entanglement of formation at most $\log_2 R$, proving the last assertion.
\end{proof}

\section{The complete binary game}
\label{sec:concrete-binary-game}

Here is a finite numerical specification of the game.  It includes every
orbit relation used in the proof, including the relation on four distinct
transvection labels.  The source group has involutory generators
$x_1,\ldots,x_{72}$ and a central involution $j$.  Its original named
generators and stabilizers are
\[
 (r,s,t,a,d,b,z)=(x_1,x_2,x_3,x_4,x_5,x_6,x_7),
\qquad r_2=x_{29},\quad r_3=x_{33}.
\]

The ten linear relations in the following table mean that the listed
variables commute pairwise and their product is $j^{b}$.
\begin{center}
\begin{tabular}{c|c|c}
row & variable indices & $b$\\\hline
1 & $8,9$ & 0\\
2 & $10,11$ & 0\\
3 & $15,2,4$ & 0\\
4 & $18,19$ & 0\\
5 & $23,27$ & 0\\
6 & $4,28,29$ & 0\\
7 & $30,32,33$ & 0\\
8 & $46,61,62$ & 0\\
9 & $6,63,64$ & 0\\
10 & $71,72$ & 1\\
\end{tabular}
\end{center}
There are also the following 82 conjugacy relations.  Each triple
$(i,j,k)$ means $x_i x_j x_i=x_k$.  Read each displayed line from left
to right, and then proceed down the table; this fixes their order.
\begin{longtable}{ccc}
$(1,2,8)$ & $(2,1,9)$ & $(2,3,10)$\\
$(3,2,11)$ & $(3,8,12)$ & $(2,12,13)$\\
$(1,13,14)$ & $(3,14,15)$ & $(3,4,16)$\\
$(1,16,17)$ & $(4,17,18)$ & $(17,4,19)$\\
$(3,17,20)$ & $(1,20,21)$ & $(4,21,21)$\\
$(1,4,22)$ & $(3,22,23)$ & $(2,4,24)$\\
$(1,24,25)$ & $(3,25,26)$ & $(2,26,27)$\\
$(3,1,28)$ & $(4,23,30)$ & $(1,3,31)$\\
$(3,31,32)$ & $(6,2,2)$ & $(6,3,3)$\\
$(6,29,29)$ & $(5,2,2)$ & $(5,29,29)$\\
$(5,33,33)$ & $(4,5,34)$ & $(3,5,35)$\\
$(1,35,36)$ & $(4,36,37)$ & $(1,37,38)$\\
$(3,38,39)$ & $(4,39,40)$ & $(3,40,41)$\\
$(1,41,42)$ & $(4,42,43)$ & $(1,43,44)$\\
$(3,44,45)$ & $(4,45,46)$ & $(34,46,46)$\\
$(34,40,40)$ & $(3,43,47)$ & $(1,47,48)$\\
$(4,48,49)$ & $(1,49,50)$ & $(3,50,51)$\\
$(4,51,52)$ & $(1,52,53)$ & $(3,53,54)$\\
$(4,54,55)$ & $(34,55,55)$ & $(3,34,56)$\\
$(1,56,57)$ & $(4,57,58)$ & $(1,58,59)$\\
$(3,59,60)$ & $(4,60,61)$ & $(61,46,46)$\\
$(34,61,62)$ & $(34,5,4)$ & $(4,6,63)$\\
$(6,63,63)$ & $(34,63,64)$ & $(34,6,6)$\\
$(3,63,65)$ & $(1,65,66)$ & $(4,66,67)$\\
$(1,67,68)$ & $(3,68,69)$ & $(4,69,70)$\\
$(34,70,70)$ & $(7,1,1)$ & $(7,2,2)$\\
$(7,3,3)$ & $(7,5,5)$ & $(6,7,71)$\\
$(7,71,72)$ &  & \\
\end{longtable}
All these integers refer to the same 72 variables.  The conjugacy-chain
construction in the proof of Theorem~\ref{thm:configuration-clifford-lpc}
gives this presentation by Tietze transformations.  In particular the
four commutation patterns for transvections are
$(0,1,0,1)$, $(0,1,0,2)$, $(0,1,2,1)$ and $(0,1,2,3)$;
the first is an involution tautology.  The two remaining affine patterns
are $(0,1,0)$ and $(0,1,2)$. 

For completeness the following finite recipe specifies every entry of
the binary matrix, without an implicit group-to-game conversion.
Let $n=72$, $m=10$, $c=82$, and enumerate the conjugacy triples above as
$(i_t,j_t,k_t)$, $1\leq t\leq c$.
First retain all $x_i$ and all ten linear rows, add $f$, add
$y_i,z_i,w_i$ for every $i$, and add $g_t$ for every $t$.
The new linear rows, all of parity zero, are
\[
 x_i+y_i+z_i=0,\qquad x_i+f+w_i=0,\qquad
                   g_t+y_{j_t}+z_{k_t}=0.
\]
The ordered list of nice conjugacy triples is
\[
 (f,y_i,z_i)\quad(1\leq i\leq n),\qquad
 (w_{i_t},y_{j_t},z_{k_t})\quad(1\leq t\leq c).
\]
For each such triple $(u,v,w)$ add seven fresh variables
$p_1,\ldots,p_7$ and the six parity-zero rows
\begin{align*}
 u+p_1+p_2&=0,&v+p_2+p_3&=0,&p_3+p_4+p_5&=0,\\
 u+p_5+p_6&=0,&w+p_6+p_7&=0,&p_1+p_4+p_7&=0.
\end{align*}
Retain all the preceding linear rows, and remove the conjugacy list.
The result is the promised binary matrix.  Order its variables as
$x_1,\ldots,x_n,f$, followed by $(y_i,z_i,w_i)$ in increasing $i$,
then the $g_t$ in increasing $t$, then the seven new variables for each
nice triple in its stated order.  Order its rows as the ten original
rows, the two rows for each $i$, the row for each $t$, and finally the
six rows for each nice triple.  Thus the system is completely specified
and has
\[
 11n+8c+1=1449\text{ variables},\qquad
                     8n+m+7c=1160\text{ equations}.
\]
There are 3475 nonzero entries.  Five rows have size two, 1155 rows have
size three, and only original row 10 has right-hand side one.
The generator maps in both stages retain each original $x_i$ and send
$j$ to the distinguished solution-group involution $J$.

The game samples uniformly one of the 3475 equation--variable
incidences.  Alice receives its equation and returns a satisfying
binary assignment for that equation.  Bob receives its variable and
returns one bit.  The verifier accepts precisely when their bits at
that variable agree.  An invalid Alice assignment is rejected.  The
answer sets have sizes at most four and two; unused Alice symbols may
be padded to make her alphabet uniformly of size four.
All incidences have a positive fixed probability, so the quantitative
soundness proof applies with constants depending only on this finite
game.

\begin{proposition}\label{prop:classical}
The classical value is $3474/3475$. The commuting-operator value
is attained and equals one.
\end{proposition}
\begin{proof}
Sum rows $10,151,153,657,\ldots,668$ over $\mathbb F_2$.
Each six-row gadget sums to $v+w=0$. The last twelve selected
rows therefore give $y_i+z_i=0$ for $i=71,72$, while rows
$151,153$ give $x_i+y_i+z_i=0$. Row 10 gives the contradiction.
Any deterministic Bob assignment must therefore cost at least
one incidence, also when Alice is allowed invalid answers.
Bob answers zero everywhere and Alice does likewise except for
a single one in row 10. This loses exactly one incidence.

For the last assertion take a sequence of finite strategies with
loss tending to zero, as constructed below. Take the Hilbert space
ultraproduct along a free ultrafilter, with the sequence of state
vectors and the coordinatewise measurement operators. The finite
POVM sums and cross-party commutators pass to the ultraproduct,
and every incidence wins with probability one. Restricting to the
cyclic subspace gives a separable realization.
\end{proof}

\subsection*{Ranks over the binary field}
The script \texttt{check-game.py} reconstructs the system from
the two tables and verifies the displayed contradiction and the
ranks of the matrix and its augmentation, respectively $1132$
and $1133$ over $\mathbb F_2$.

The first representation extension can be checked in the faithful
Laurent polynomial representation of $C_2*C_2$ over
$\mathbb Q[t,u]/(tu-1)$. Take the two involutions
\[
 \begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 \begin{pmatrix}0&t\\u&0\end{pmatrix}.
\]
Their product is diagonal of infinite order. For the second extension
one can use the regular representation of $(C_2)^2\rtimes C_2$.
Right multiplication gives its eight-dimensional commutant.

\noindent The conversion with squared error and unchanged shared dimension in the following section is established in \cite[Proposition~4.4(a)]{SlofstraVidick}.  We give a complete sequential-POVM proof and an explicit constant for each row size.

\section{Squared-error completeness for linear-system games}
\label{sec:squared-error-linear-game}

For a linear map $T:\mathbb C^d\to\mathcal K$, write
$\|T\|_{2,d}^2=d^{-1}\operatorname{Tr}(T^*T)$.
This convention also applies to rectangular isometries and their
defects.  A reflection is a Hermitian unitary.

\begin{lemma}[Sequential measurements]
\label{lem:sequential-reflection-intertwining}
Let $X_1,\ldots,X_m\in M_d(\mathbb C)$ be reflections.
For $a=(a_1,\ldots,a_m)\in\{\pm1\}^m$ put
\[
 P_i^{a_i}=\frac{I+a_iX_i}{2},\qquad
 K_a=P_m^{a_m}\cdots P_1^{a_1},\qquad
 V=\sum_a |a\rangle\otimes K_a.
\]
Then $V$ is an isometry.  Let $D_i$ multiply the outcome register
by $a_i$, and put
\[
 e_i=\|D_iV-VX_i\|_{2,d},\qquad
 c_{ij}=\|[X_i,X_j]\|_{2,d}.
\]
The complete sequential measurement satisfies
\begin{equation}\label{eq:sequential-intertwining-bound}
 e_i\leq\frac1{\sqrt2}\sum_{j<i}c_{ij}.
\end{equation}
For $s\in\{\pm1\}$, define
$p=\|X_1\cdots X_m-sI\|_{2,d}$.
On the maximally mixed input, the probability of an outcome with
$\prod_i a_i\ne s$ is at most
\begin{equation}\label{eq:sequential-parity-bound}
                 \frac14\left(p+\sum_i e_i\right)^2.
\end{equation}
\end{lemma}

\begin{proof}
Successively summing $K_a^*K_a$ over $a_m,\ldots,a_1$ gives
$\sum_aK_a^*K_a=I$, proving the isometry assertion.
For a fixed $i$, the outcome-$a$ component of its defect is
\[
 a_iK_a-K_aX_i
 =\sum_{j<i}P_m^{a_m}\cdots P_{j+1}^{a_{j+1}}
              [X_i,P_j^{a_j}]
              P_{j-1}^{a_{j-1}}\cdots P_1^{a_1}.
\]
Here the equality $a_iP_i^{a_i}=P_i^{a_i}X_i$ moves $X_i$
to the right of its own projection before it passes the earlier ones.
Let $F_{ij}$ be the rectangular map whose outcome components are
the summands with this fixed $j$.  Since
$[X_i,P_j^{a_j}]=(a_j/2)[X_i,X_j]$, summing squared norms over
$a_j$ gives a factor $1/2$.
The later sequential projections have
$\sum L_a^*L_a=I$, while the earlier projections have
$\sum R_aR_a^*=I$.  The latter identity follows by summing from
the first projection to the last; it is also unitality of the
composition of the corresponding pinching channels.  Therefore
\[
 \|F_{ij}\|_{2,d}^2
 =\frac1{2d}\operatorname{Tr}([X_i,X_j]^*[X_i,X_j])
 =\frac12c_{ij}^2.
\]
The triangle inequality for the rectangular norm proves
\eqref{eq:sequential-intertwining-bound}.

The $D_i$ are commuting reflections.  A unitary telescoping gives
\[
 \|D_1\cdots D_mV-VX_1\cdots X_m\|_{2,d}
                                                    \leq\sum_i e_i.
\]
Every factor on the right of a defect is a unitary, and every
factor on its left is a unitary on the output, so the rectangular
norm is unchanged.  Hence
\[
 \|(D_1\cdots D_m-sI)V\|_{2,d}
                                                    \leq p+\sum_i e_i.
\]
The outcome-space projection onto the wrong parity is
$(I-sD_1\cdots D_m)/2$.  Its squared norm after $V$ on
the maximally mixed input is exactly the wrong-parity probability.
This proves~\eqref{eq:sequential-parity-bound}.
\end{proof}

\begin{proposition}[An explicit completeness conversion]
\label{prop:squared-error-linear-game-completeness}
Fix a finite binary system $Ax=b$ whose nonempty rows contain at
most $k$ variables, and its solution group with distinguished
central involution $J$.  Suppose a unitary assignment in $M_d$
maps $J$ exactly to $-I$ and maps each defining involution,
commutation and row-parity relator within $\eta$ of the identity
in normalized Hilbert--Schmidt norm.

Then the associated linear-system game has a strategy on the
maximally entangled state $\Phi_d$, using local POVMs, whose
failure probability on every tested equation--variable pair is
at most $C_k\eta^2$, where one may take
\begin{equation}\label{eq:squared-error-game-constant}
 C_k=\frac14\left[
       \frac{25(k-1)^2}{2}
       +\left(k+1+\frac{5k(k-1)}{2\sqrt2}\right)^2
                         \right].
\end{equation}
Alice always returns a satisfying assignment for her equation.
The shared state has local dimension $d$ and entanglement
$\log_2d$.  In particular, the conversion preserves the squared
order of the representation error without increasing the shared
state dimension.
\end{proposition}

\begin{proof}
Write $U_i$ for the assigned unitary.  Spectrally round it to the
reflection $X_i$ which replaces $e^{it}$ by the sign of $\cos t$.
The scalar inequality
\[
  |e^{it}-\operatorname{sgn}(\cos t)|^2
       =2-2|\cos t|\leq\tfrac12|e^{2it}-1|^2
\]
gives $\|X_i-U_i\|_{2,d}\leq\eta$.
For two variables in one row, changing the entries in their
commutator adds at most $4\eta$ to the original defect, and
therefore
\[
 \|[X_i,X_j]\|_{2,d}\leq5\eta.
\]
For a row of length $m$ and sign $s=(-1)^{b_r}$, telescoping its
product gives
\[
                 \|X_1\cdots X_m-sI\|_{2,d}\leq(m+1)\eta.
\]
These estimates hold uniformly for every row, with any fixed
ordering of its variables used in the group presentation.

Bob measures $X_i$ when asked for variable $i$.
For a given equation, Alice sequentially measures the transposes
$X_1^T,\ldots,X_m^T$ and records their signs.
Transposition preserves the commutator norms.  The row product
of the transposes is the transpose of the reversed product,
which is the adjoint of the original product of reflections;
its distance to $sI$ is therefore the same.
Apply Lemma~\ref{lem:sequential-reflection-intertwining} to
these transposed reflections.  The identity
$(X_i^T\otimes I)|\Phi_d\rangle=(I\otimes X_i)|\Phi_d\rangle$
shows that the probability of disagreement between Bob's sign
and Alice's uncorrected $i$th sign is exactly $e_i^2/4$.
Her wrong-parity probability is at most
$\tfrac14(p+\sum_i e_i)^2$, since her reduced input is $I/d$.

Whenever the recorded parity is wrong, Alice replaces her
assignment by one fixed satisfying assignment for that row.
Such an assignment exists for every nonempty binary row.
This deterministic correction increases the disagreement
probability by at most the wrong-parity probability.
Consequently every tested pair fails with probability at most
\[
 \frac14\left(e_i^2+\left(p+\sum_j e_j\right)^2\right).
\]
The preceding bounds give
\[
 e_i\leq\frac{5(m-1)}{\sqrt2}\eta,
 \qquad
 \sum_i e_i\leq\frac{5m(m-1)}{2\sqrt2}\eta,
 \qquad p\leq(m+1)\eta.
\]
Substitution and $m\leq k$ give
\eqref{eq:squared-error-game-constant}.  Sequential measurements
and deterministic classical correction define a POVM on
Alice's original $d$-dimensional space, so no enlargement of
the shared state is used.
\end{proof}

\begin{remark}
An empty row with right-hand side zero can be omitted.  An empty
row with right-hand side one forces $J=1$ and admits no exact
negative-sign approximate assignment of error less than two.
The proposition therefore covers the games constructed from
the signed affine-configuration models in the small-error regime.
The construction is a supporting completeness lemma; its
application to a particular quantitative model requires that
model's full dimension and relation-error estimates.
\end{remark}

\section{Signed affine hash models and matching resource powers}
\label{sec:signed-affine-hash-models}

All Hilbert--Schmidt norms in this section use the normalized
trace.  We retain the complete configuration group
$G=C(V)\rtimes A$ of
Theorem~\ref{thm:configuration-clifford-lpc}, together with its
finite involutory linear-plus-conjugacy presentation over $j$.
The finite affine hash space and the clock construction are
adapted from Douglas and Mghirbi
\cite[Section~7.1]{DouglasMghirbiConfiguration}.  Their finite
lamp model is replaced by the entire regular Clifford algebra.
This change preserves the central sign exactly and gives
unitary models for the particular presentation needed here.

\begin{lemma}[Finite signed affine model]
\label{lem:finite-signed-affine-hash}
Let $W$ be a $D$-dimensional vector space over $\mathbb F_2$,
let $k\geq1$, and put $M=2^k$.  There is a Hilbert space
$\mathcal H_{W,k}$ of dimension
\[
                     2^{k(D+1)+M}
\]
with reflections $Z_v$, $v\in W$, and a unitary representation
$U$ of $\operatorname{AGL}(W)$ such that
\begin{align}
 U(a)Z_vU(a)^*&=Z_{av},
                                      \label{eq:hash-exact-covariance}\\
 \|Z_vZ_wZ_vZ_w+I\|_2^2&=\frac4M
                         \qquad(v\ne w).\label{eq:hash-signed-pair}
\end{align}
The distinguished central involution is represented by $-I$.
More generally, on any set of $l$ distinct labels, all Clifford
word identities hold on a common direct summand of relative
dimension at least $1-\binom l2/M$.
\end{lemma}

\begin{proof}
Let $\mathcal C_M$ be the complex Clifford algebra on the
$M$ labels of $\mathbb F_2^k$, with its ordered monomials as
an orthonormal basis.  Left multiplication by its generator
$\gamma_y$ is a Hermitian involution $\Gamma_y$ on the
$2^M$-dimensional regular Hilbert space.  Its matrices are
signed permutations, and
$\Gamma_y\Gamma_{y'}=-\Gamma_{y'}\Gamma_y$ for $y\ne y'$.
Put
\[
 \mathcal H_{W,k}
 =\ell^2\bigl(\operatorname{Aff}(W,\mathbb F_2^k)\bigr)
                       \otimes\mathcal C_M.
\]
Define, on every hash fibre,
\[
 Z_v(|\eta\rangle\otimes\xi)
       =|\eta\rangle\otimes\Gamma_{\eta(v)}\xi,
 \qquad
 U(a)(|\eta\rangle\otimes\xi)
       =|\eta\circ a^{-1}\rangle\otimes\xi.
\]
Precomposition permutes the complete set of affine maps,
so $U$ is a unitary representation.  Applying its three
factors gives~\eqref{eq:hash-exact-covariance} exactly.

Write a uniform affine map as $\eta(v)=T(v)+c$.
For $v\ne w$, the random variable $T(v-w)$ is uniform on
$\mathbb F_2^k$, so $\Pr(\eta(v)=\eta(w))=1/M$.
The operator in~\eqref{eq:hash-signed-pair} is zero on
noncolliding fibres and $2I$ on colliding fibres.  This
proves the equality of squared norms.  A union bound over
pairs proves the last assertion: on each injective fibre,
the corresponding Clifford generators satisfy all the
defining relations on those labels.  There are
$2^{k(D+1)}$ affine maps, proving the dimension formula.
\end{proof}

\subsection{One common coordinate space for the clock}

Write
\[
 \Lambda=\{(u_1,u_2,u_3)\in\mathbb Z^3:
                                  u_1+u_2+u_3=0\}.
\]
The eventual translation and ray permutation of an element
of $E$ give the quotient $\Lambda\rtimes S_3$.  We index a
translation by its output ray, so the multiplication is
$(u,\pi)(v,\rho)=(u+\pi v,\pi\rho)$.  The homomorphism
extends to
\[
 \pi_A:A\longrightarrow\Lambda\rtimes S_3,
 \qquad \ker\pi_A=V\rtimes\operatorname{GL}_{\rm fin}(V).
\]
For $c=(u,\rho)$ choose the coordinate permutation
\[
               s_c=g^{-u_2}h^{-u_3}\rho\in E,
\]
where a fixed word in $r,s$ represents each of the six ray
permutations.  Thus $\pi_A(s_c)=c$ and the word length of
$s_c$ is $O(1+\|u\|_\infty)$.

The finite clock is
\[
 B_m=\Lambda_m\times S_3,\qquad
 \Lambda_m=\{u\in\Lambda:\|u\|_\infty\leq m\}.
\]
It has $6(3m^2+3m+1)$ points.  The set $\Lambda_m$ is
invariant under coordinate permutations.  If a fixed word
has total translation displacement at most $T$, every
prefix of that word remains in $B_m$ when its initial
clock lies in $B_{m-T}$.  For $m\geq T\geq1$,
\begin{equation}\label{eq:hexagonal-clock-boundary}
 1-\frac{|B_{m-T}|}{|B_m|}
 =\frac{3T(2m-T+1)}{3m^2+3m+1}
                                      \leq\frac{3T}{m}.
\end{equation}

We record why all clocks use a single finite coordinate
space.  Fix the finitely many affine generators $a$ in the
presentation.  Whenever $c,\pi_A(a)c\in B_m$, put
\begin{equation}\label{eq:signed-clock-cocycle}
 \alpha(a,c)=s_{\pi_A(a)c}^{-1}a s_c.
\end{equation}
This lies in $V\rtimes\operatorname{GL}_{\rm fin}(V)$.
There is a constant $C_0$, independent of $m$, such that
all these affine transformations belong to
$\operatorname{AGL}(W_R)$ for the same space
\[
 W_R=\mathbb F_2^{\{1,2,3\}\times\{0,\ldots,R\}},
                    \qquad R=\lceil C_0(m+1)\rceil,
\]
and act identically outside its coordinates.  Here and
below the finite coordinate set may be enlarged by one
fixed amount without changing a bound.

To verify this support statement, expand the finitely many
generators in $g,h,r,s$, the transvection $d$, and the
translation $b$.  The word in~\eqref{eq:signed-clock-cocycle}
has length $O(m+1)$.  The finite generators $d,b$ affect
only a fixed initial coordinate set; $g,h$ and their
inverses change a height by at most one, and $r,s$ only
permute rays.  A basis vector starting above the sum of
that fixed cutoff and the word length never encounters
the finite part.  The quotient of the cocycle is trivial,
so this vector returns to itself.  The images of the
remaining low basis vectors, and the translation vector,
have height at most the cutoff plus twice the word
length.  The stated common $R$ therefore contains their
complete support.  The same choice contains
$s_c^{-1}v$ for every fixed Clifford label $v$ named in
the presentation and every $c\in B_m$.

\begin{theorem}[Signed models of the complete presentation]
\label{thm:signed-affine-clock-models}
There is a constant $C$ such that, for all integers
$m\geq C$ and $k\geq1$, the finite presentation of $G$
has a unitary assignment in dimension
\begin{equation}\label{eq:signed-clock-dimension}
 d_{m,k}=6(3m^2+3m+1)\,2^{k(D_m+1)+2^k},
                         \qquad D_m\leq C(m+1),
\end{equation}
which maps every original presenting generator to an
exact Hermitian involution and $j$ exactly to $-I$.
Every defining relation has squared normalized
Hilbert--Schmidt error at most
\begin{equation}\label{eq:signed-clock-error}
                         C\left(\frac1m+2^{-k}\right).
\end{equation}
The assignment retains the entire finite presentation;
its error bound holds simultaneously for all relations.
\end{theorem}

\begin{proof}
The presentation constructed in
Theorem~\ref{thm:configuration-clifford-lpc} can be named
so that each noncentral presenting generator is either
an affine involution in $A$ or an element $j^e z_v$.
Indeed every auxiliary generator used for $E$, the point
stabilizers and the affine indexed relations is an affine
involution.  The Clifford part introduces only
$z=z_0$, $y=bzb=z_{e_0}$ and $jy$.
The complete compiler in Section~\ref{sec:concrete-binary-game}
uses precisely these names.

Use the common $W_R$ above and the Hilbert space
$\ell^2(B_m)\otimes\mathcal H_{W_R,k}$.
For an affine presenting involution $a$, whenever
$c'=\pi_A(a)c$ lies in $B_m$, set
\[
 F_a(|c\rangle\otimes\xi)
       =|c'\rangle\otimes U(\alpha(a,c))\xi.
\]
On clocks for which $c'\notin B_m$, let $F_a$ be the
identity on the entire hash--Clifford fibre.  The retained
clock transitions form complete one- or two-point orbits,
because $a^2=1$.  The exact cocycle identity gives
$\alpha(a,c')\alpha(a,c)=1$, and hence this completion
is an exact Hermitian involution.  The formula also covers
one-point orbits, for which the fibre action is itself
involutory.

For a presenting generator $j^e z_v$, put
\[
 F_{j^e z_v}(|c\rangle\otimes\xi)
     =(-1)^e|c\rangle\otimes Z_{s_c^{-1}v}\xi.
\]
This is again a Hermitian involution.  Finally assign
$F_j=-I$ on the whole Hilbert space.

Consider any one of the finite defining relation words.
Let $l$ bound its number of noncentral letters, and let
$T$ bound the sum of the infinity norms of their quotient
translations.  Both bounds can be chosen uniformly over
the finite relation list.  On an initial clock in
$B_{m-T}$, every intermediate clock is retained, so the
cocycle formulas apply without a boundary completion.
Their affine product is the identity because the original
word is a relation in $G$.

Use~\eqref{eq:hash-exact-covariance} to move all affine
fibre maps to the right.  What remains is the corresponding
signed Clifford word on at most $l$ labels in the same
$W_R$.  The cocycle identity and the section $s_c$
show that this is the coordinate transport of the
original relation; no independently chosen coordinate
model has been substituted at any intermediate clock.
The source Clifford word equals its stated central sign.
When the initial affine hash is injective on its distinct
labels, the identical relation holds in the regular
Clifford fibre by Lemma~\ref{lem:finite-signed-affine-hash}.
Precomposition by any of the affine maps merely permutes
the hash space, so the exceptional hash fraction is at
most $\binom l2/2^k$ for every good clock.

The product agrees exactly with the required scalar on
all other complete fibres.  Two unitaries differ in
operator norm by at most two, so its squared normalized
Hilbert--Schmidt error is at most
\[
       4\left(\frac{3T}{m}+\binom l2\,2^{-k}\right).
\]
The same estimate applies to the row commutations and
conjugacy relations.  All square and centrality relations
already hold exactly.  Taking the maximum over the finite
relation list proves~\eqref{eq:signed-clock-error}.
The dimension in~\eqref{eq:signed-clock-dimension} follows
from Lemma~\ref{lem:finite-signed-affine-hash} and
$D_m=\dim W_R=3(R+1)$.
\end{proof}

\begin{corollary}[Quantitative completeness for the fixed game]
\label{cor:configuration-game-matching-upper}
The fixed linear-system game $\mathcal C$ associated with
the configuration presentation has, for every sufficiently
small $\varepsilon>0$, a strategy on a maximally entangled
state of local dimension $d(\varepsilon)$ with failure
probability at most $\varepsilon$ and
\begin{equation}\label{eq:configuration-game-log-dimension-upper}
 \log_2 d(\varepsilon)
             \leq C\varepsilon^{-1}\log_2(2+\varepsilon^{-1}).
\end{equation}
Alice uses at most four answers per question and Bob uses
two.  The number of questions is fixed, independently of
$\varepsilon$.
\end{corollary}

\begin{proof}
The two generator-preserving extensions of
\cite[Lemma~4.4, Proposition~4.2 and Remark~4.5]{SlofstraNonclosed}
turn the assignment of
Theorem~\ref{thm:signed-affine-clock-models} into an assignment
for the solution group in dimension $4d_{m,k}$, with
normalized Hilbert--Schmidt error at most $75$ times the
source error.  The original generators and $j$ restrict to
four copies of their original values, so the new
distinguished central involution remains exactly $-I$.

Every row of the complete binary system has at most three
variables.  Proposition~\ref{prop:squared-error-linear-game-completeness}
therefore gives a strategy on $\Phi_{4d_{m,k}}$ with
failure at most $C'(m^{-1}+2^{-k})$.  This step uses the
complete sequential POVM and deterministic parity
correction, and has no change of shared dimension.
Choose $m=\lceil 2C'/\varepsilon\rceil$ and the least $k$
with $2^k\geq2C'/\varepsilon$.  Then
$m,2^k=O(\varepsilon^{-1})$ and
$k=O(\log(2+\varepsilon^{-1}))$.
Taking the logarithm of~\eqref{eq:signed-clock-dimension}
proves~\eqref{eq:configuration-game-log-dimension-upper}.
A binary equation of length at most three has at most
four satisfying assignments, which proves the answer
bound.  Smaller answer sets can be padded by unused
symbols.
\end{proof}

\begin{theorem}[Nonuniform Schmidt amplitudes]\label{thm:taper}
For every sufficiently small $\varepsilon>0$ the same binary game has an explicit pure strategy of failure at most $\varepsilon$ with $\log_2 d\le C/\varepsilon$ on each side.
\end{theorem}
\begin{proof}
The uniform state charges the fraction of clocks meeting the boundary. A linear taper makes the squared cost of a single translation $O(m^{-2})$, allowing the radius to be reduced to order $\varepsilon^{-1/2}$.

On the basis of Theorem~\ref{thm:signed-affine-clock-models} take the diagonal matrix $D$ constant on every clock fibre, proportional there to
$(1-\|u\|_\infty/m)_+$ for $c=(u,\rho)$. Normalize $\operatorname{Tr}D^2=1$. Write $\|\cdot\|_F$ for the unnormalized Frobenius norm. Every presenting generator is a signed permutation $U$ and
\[
 \|[D,U]\|_F=O(1/m),\qquad
 \|(U(r)-I)D\|_F=O(m^{-1}+2^{-k/2})
\]
for every defining relator $r$. For the first estimate a generator changes the radius by at most a constant, including at a completed boundary clock. At least a constant fraction of clocks have unnormalized amplitude at least $1/2$. For the second, the outer strip of fixed width has total squared weight $O(m^{-3})$, and on every other clock the exceptional hash fraction is $O(2^{-k})$ as before.

Here are details of the passage to the binary system with this nonuniform state. Put $\tau=m^{-1}+2^{-k/2}$. For a bounded word $W$, $\|[D,W]\|_F=O(\tau)$ by telescoping. Thus any fixed consequence of the defining relations has weighted error $O(\tau)$, since a right suffix can be moved past $D$ at that cost. The two block constructions of \cite[Lemma 4.4 and Proposition 4.2]{SlofstraNonclosed} use only block permutations with fixed words as nonzero entries. Double $D$ at each stage by $I_2\otimes D/\sqrt2$. To make the verification explicit, write $[a,b]_{\rm d}$ for diagonal blocks and $[a,b]_{\rm o}$ for upper-right and lower-left blocks. At the first stage use
\[
 x_i'=[x_i,x_i]_{\rm d},\quad y_i=[x_i,1]_{\rm d},\quad z_i=[1,x_i]_{\rm d},\quad
 f=[1,1]_{\rm o},\quad w_i=[x_i,x_i]_{\rm o},\quad g_t=y_{j_t}z_{k_t}.
\]
At the second stage double old variables diagonally and for a nice triple $(u,v,w)$ use, in order,
\[
 [u,u]_{\rm o},\ [1,1]_{\rm o},\ [v,v]_{\rm o},\ [vu,uv]_{\rm o},\ 
 [vuv,u]_{\rm d},\ [vw,1]_{\rm d},\ [v,w]_{\rm d}.
\]
All are reflections since $v,w$ commute exactly in these blocks. Multiplying along each row uses only $uvu=w$, the involution identities and $vw=wv$. Thus the final reflections $X_i$ have commutators with the doubled weight $O(\tau)$ in Frobenius norm, and the row products and within-row commutators have weighted defects $O(\tau)$. We continue to write $D$ for the doubled weight.

Use the unit vector $\sum_i D_{ii}|ii\rangle$, Bob's reflections $X_i$ and Alice's sequential transposed reflections with the parity correction above. To check the error directly, let $P$ be the ordered product of Alice's outcome projections for one row, last measurement on the left, with signs $s_j$. For any tested position $j$, $P X_j^T=s_jP$ up to weighted error $O(\tau)$ by commuting through the earlier projections. The transposed estimates hold since moving $D$ across each bounded word costs $O(\tau)$. Consequently
\[
 \|P D X_j^T-s_j P D\|_F=O(\tau).
\]
The squared norm divided by four is the probability of that branch and disagreement. Likewise $P$ times the transposed row product equals $(\prod_j s_j)P$ to weighted error $O(\tau)$. The row relation therefore gives $\|PD\|_F=O(\tau)$ on each wrong-parity branch. There are at most eight branches. After correction the failure is $O(m^{-2}+2^{-k})$.

Choose $m\asymp\varepsilon^{-1/2}$ and $2^k\asymp\varepsilon^{-1}$ with sufficiently large constants. The logarithm of four times~\eqref{eq:signed-clock-dimension} is $O(km+2^k)=O(\varepsilon^{-1})$.
\end{proof}

\begin{corollary}[The resource exponent of one fixed game]
\label{cor:configuration-game-resource-exponent}
Let $\beta=2(6+\log_2 107)<26$.  For each sufficiently
small $\varepsilon>0$, every finite-dimensional mixed-state
strategy for $\mathcal C$ with failure at most
$\varepsilon$ satisfies
\[
 \min\{D_{A\to B},D_{B\to A}\}
    \geq\frac{c}{\varepsilon
                   (\log_2(2+\varepsilon^{-1}))^\beta}.
\]
The same lower bound holds for its entanglement cost,
entanglement of formation and the logarithm of either
local dimension.  For each of these resources, its
infimum among such strategies is at most
$C\varepsilon^{-1}$.
Consequently every one of these resource functions has
logarithmic growth exponent one:
\[
 \lim_{\varepsilon\downarrow0}
       \frac{\log R(\varepsilon)}{\log(1/\varepsilon)}=1.
\]
In particular the minimum local dimension required by
the fixed game is
$\exp(\varepsilon^{-1+o(1)})$.

The corresponding infimum of the unassisted quantum
capacity of a channel used once to prepare a strategy
from a local reference--input state has the same exponent,
with no preshared entanglement in that preparation.
\end{corollary}

\begin{proof}
The lower bounds, including the original mixed-state and
single-use channel assertions, are those of
Theorem~\ref{thm:configuration-clifford-fixed-game}.
The strategy in
Corollary~\ref{cor:configuration-game-matching-upper} is
maximally entangled, so its one-way distillable
entanglement in either direction, entanglement cost and
entanglement of formation all equal $\log_2d(\varepsilon)$.
Its two local dimensions are equal. For the stronger bound use Theorem~\ref{thm:taper} and bound the pure-state entropy by the logarithm of either local dimension. This proves all
upper bounds and the limit, since powers of the logarithm
have zero logarithmic growth exponent.
For the channel upper bound, prepare the state of Theorem~\ref{thm:taper}
locally between the reference and channel input and send
the input through the identity channel of that dimension.
Its unassisted quantum capacity is
$\log_2d(\varepsilon)$, while its output realizes the same
strategy.  The previously proved single-use capacity
witness supplies the matching lower exponent.
\end{proof}

\section{An attainable hyperlinear profile of exponent two}
\label{sec:matching-configuration-hyperlinear-profile}

Fix the complete finite presentation of $G$ used above.
For $0<\delta\leq2$ let
$\operatorname{hlp}_G(j;\delta,\eta)$ be the least dimension
of a unitary assignment for which every defining relator
has normalized Hilbert--Schmidt error at most $\eta$ and
$\|\phi(j)-I\|_2\geq\delta$.
Let $d_-(\eta)$ be the same minimum with the additional
requirement $\phi(j)=-I$.  These minima are finite by the
signed models already constructed.

\begin{lemma}[Compression to an exact negative central sign]
\label{lem:whole-presentation-negative-compression}
Consider any fixed finite presentation by involutions,
with a distinguished central involution $j$.  Include all
square and centrality relations in its defining list.
There is a constant $C$ depending only on the maximum
relator length such that every $d$-dimensional
$\eta$-representation with
\[
 \|\phi(j)-I\|_{2,d}\geq\delta,
                    \qquad 0<\eta\leq\delta/2,
\]
produces a $p$-dimensional $C\eta/\delta$-representation
with $1\leq p\leq d$, exact Hermitian involutions for all
generators, and exact central sign $-I_p$.
\end{lemma}

\begin{proof}
Write $U=\phi(j)$ and $X_i=\phi(x_i)$.  Spectrally round
$U$ and each $X_i$ to the Hermitian involutions
\[
 J=\operatorname{sgn}(\operatorname{Re}U),\qquad
 S_i=\operatorname{sgn}(\operatorname{Re}X_i).
\]
The scalar inequality
$|e^{it}-\operatorname{sgn}(\cos t)|\leq|e^{2it}-1|$
gives
$\|J-U\|_{2,d},\|S_i-X_i\|_{2,d}\leq\eta$.
Set $P=(I-J)/2$, $p=\operatorname{rank}P$ and
$\alpha=p/d$.  Since
\[
 2\sqrt\alpha=\|J-I\|_{2,d}
                       \geq\delta-\eta\geq\delta/2,
\]
we have $\alpha\geq\delta^2/16$ and $p\geq1$.
The source centrality relation and the rounding bounds
give $\|[S_i,J]\|_{2,d}\leq5\eta$.

Put $Q=I-P$ and $A_i=PS_iP$ on $PH$.
Because $S_i$ is Hermitian, its two off-diagonal blocks
have equal Hilbert--Schmidt norms, and
\[
 \|[S_i,J]\|_{2,d}^2
          =\frac8d\operatorname{Tr}(PS_iQS_iP).
\]
Thus
\[
 e_i:=\|QS_iP\|_{2,p}
       \leq\frac{5\eta}{2\sqrt{2\alpha}}
       \leq\frac{10\eta}{\delta}.
\]
The compression $A_i$ is a Hermitian contraction.
Let $T_i=\operatorname{sgn}(A_i)$, with sign $+1$ at zero.
The scalar estimate $(1-|t|)^2\leq1-t^2$ on $[-1,1]$
gives
\[
 \|T_i-A_i\|_{2,p}^2
 \leq\operatorname{tr}_p(I-A_i^2)=e_i^2.
\]
The orthogonality of the two target blocks then yields
\[
 \|S_iP-PT_i\|_{2,p}\leq\sqrt2e_i
                          \leq15\eta/\delta,
 \qquad
 \|X_iP-PT_i\|_{2,p}\leq19\eta/\delta.
\]
The analogous estimate for an inverse letter is identical,
since $X_i^{-1}P-PT_i=-X_i^{-1}(X_iP-PT_i)T_i$.
For the central letter use
\[
                   \|UP+P\|_{2,p}\leq4\eta/\delta.
\]

Let $T(j)=-I_p$ and extend the assignments multiplicatively
to words.  Rectangular unitary telescoping shows that for
every word $w$ of length $l$,
\[
       \|\phi(w)P-PT(w)\|_{2,p}
                                      \leq19l\eta/\delta.
\]
If $w$ is a defining relator, its original error on $PH$
is at most $\eta/\sqrt\alpha\leq4\eta/\delta$.
Consequently
\[
                \|T(w)-I_p\|_{2,p}
                                   \leq(19l+4)\eta/\delta.
\]
Every $T_i$ is an exact Hermitian involution, and the new
central sign is exactly scalar.  Taking the maximum over
the fixed defining list proves the lemma.
\end{proof}

\begin{theorem}[Matching hyperlinear power]
\label{thm:configuration-hyperlinear-exponent-two}
For the explicit finitely presented elementary amenable
group $G$ and its central involution $j$, put
\[
               \theta=2(6+\log_2 107)<26.
\]
There are constants $c,C,t_0>0$ such that
\begin{equation}\label{eq:configuration-profile-lower}
 \log_2\operatorname{hlp}_G(j;\delta,\eta)
 \geq c\frac{(\delta/\eta)^2}
                   {(\log_2(2+\delta/\eta))^\theta}
\end{equation}
for $0<\delta\leq2$ and $\delta/\eta\geq t_0$, while
\begin{equation}\label{eq:configuration-profile-upper}
 \log_2 d_-(\eta)
                 \leq C\eta^{-2}\log_2(2+\eta^{-1})
\end{equation}
for all sufficiently small $\eta>0$.
In particular, for each fixed $0<\delta\leq2$,
\[
 \operatorname{hlp}_G(j;\delta,\eta)
       =\exp(\eta^{-2+o(1)}),\qquad
 d_-(\eta)=\exp(\eta^{-2+o(1)})
                         \quad(\eta\downarrow0).
\]
Every positive error admits finite-dimensional models;
every exact finite-dimensional representation kills $j$.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:whole-presentation-negative-compression}
to an arbitrary separated approximation and write
$\zeta=C\eta/\delta$ for the resulting error in dimension
$p\leq d$.  For $q=2^N$, the configuration words give
exact Hermitian involutions $A_v$: each is a unitary
conjugate of the image of $z$.  Their pair-relator areas
are at most $C_1N^\kappa$, where
$\kappa=6+\log_2 107$.

Normalized Hilbert--Schmidt norm is invariant under
left and right multiplication by unitaries.  A product
of $a$ conjugated defining relators consequently has
error at most $a\zeta$, with no dependence on the lengths
of the conjugating words.  The same holds for inverse
relators and free cancellations.  Since the sign is
exactly $-I_p$, we obtain
\[
             \|\{A_v,A_w\}\|_{2,p}
                         \leq C_2N^\kappa\eta/\delta.
\]
Use the maximally entangled state $\Phi_p$ and Bob's exact
transpose mirrors $A_v^T$.  All consistency errors vanish.
The state-dependent Clifford certificate therefore gives
\[
 \frac\Delta{4q}
 \leq C_3 qN^{2\kappa}(\eta/\delta)^2.
\]
Whenever the right hand side is at most $1/64$,
Theorem~\ref{thm:state-dependent-clifford-entropy} yields
\[
                    \log_2 p\geq q/4.
\]

Put $t=\delta/\eta$ and
$L=\log_2(2+t)$.  Choose a fixed sufficiently small
$a>0$, and, for $t$ sufficiently large, set
\[
 N=\left\lfloor\log_2\frac{a t^2}{L^{2\kappa}}\right\rfloor.
\]
Then $N\geq1$, $N\leq2L$, and
\[
 \frac{at^2}{2L^{2\kappa}}\leq q
                  \leq\frac{at^2}{L^{2\kappa}}.
\]
Taking $a\leq(64C_3 2^{2\kappa})^{-1}$ makes the entropy
threshold hold.  Thus $\log_2d\geq\log_2p\geq q/4$,
which proves~\eqref{eq:configuration-profile-lower}.

For the upper bound use
Theorem~\ref{thm:signed-affine-clock-models} with
$m$ and $2^k$ of order $\eta^{-2}$, choosing their fixed
constants so that every relation error is at most $\eta$.
Its exact negative sign gives separation two.  Its
dimension formula proves~\eqref{eq:configuration-profile-upper}.
The two bounds give the asserted power exponents for
every fixed positive separation.  The last sentence
combines these approximants with the exact
Clifford representation obstruction already proved.
\end{proof}

\begin{corollary}[Permutation approximations with a fixed separated word]
\label{cor:configuration-central-permutation-profile}
Let $p_G(j;\delta,\varepsilon)$ be the least number of points
in a permutation assignment for the same finite presentation,
with normalized Hamming error at most $\varepsilon$ on every
relator and Hamming distance at least $\delta$ from the
identity for the central word $j$.
For each fixed $0<\delta\leq1$, this minimum is finite and
\[
             p_G(j;\delta,\varepsilon)
                    =\exp(\varepsilon^{-1+o(1)}).
\]
More precisely, with $\theta=2(6+\log_2 107)$ and constants
depending on the fixed separation,
\[
 \frac{c_\delta\varepsilon^{-1}}
               {(\log_2(2+\varepsilon^{-1}))^\theta}
 \leq\log_2p_G(j;\delta,\varepsilon)
 \leq C\varepsilon^{-1}\log_2(2+\varepsilon^{-1}).
\]
This is a presentation profile with one distinguished
separated word; no separation of every element in a
growing ball is part of its definition.
\end{corollary}

\begin{proof}
Every matrix in the signed hash construction is a signed
permutation of its complete basis.  A signed permutation
$e_a\mapsto\sigma_a e_{\pi(a)}$ acts faithfully on the
doubled basis by
\[
                (a,s)\longmapsto(\pi(a),\sigma_a s),
                         \qquad s\in\{1,-1\}.
\]
This is a group homomorphism into the ordinary permutation
group.  The exact central sign $-I$ becomes the flip of
every doubled basis pair, so its Hamming separation is one.
Every relator fixes each complete basis fibre on which the
signed model is the identity.  The clock and collision
count in the signed-model proof therefore gives Hamming
error $O(m^{-1}+2^{-k})$.  Taking $m,2^k$ of order
$\varepsilon^{-1}$ proves the upper bound, with only a
factor two in the number of points.

Conversely, for permutation matrices $P,Q$ on $d$ points,
\[
                    \|P-Q\|_{2,d}^2=2d_H(P,Q).
\]
A permutation assignment in the definition consequently
gives a $\sqrt{2\varepsilon}$-representation with central
separation at least $\sqrt{2\delta}$.  Apply
\eqref{eq:configuration-profile-lower} and absorb the
fixed separation into the constants.  This proves the
lower bound and the logarithmic power exponent one.
\end{proof}

\section{The affine action in two coordinates}

The four points of $\mathbb F_2^2$ give a small example of both
representations. Their affine group has order $24$ and permutes
them as $S_4$. In the regular Clifford algebra the sixteen ordered
monomials $e_A$ are indexed by subsets. For two subsets $A,B$,
\[
 e_Ae_B=(-1)^{|\{(a,b)\in A\times B:a>b\}|}e_{A\triangle B}.
\]
Bilinearity of the exponent over $\mathbb F_2$ gives associativity
on all $16^3$ triples. Permuting the four generators gives the
affine action, with the sign of the reordering on each monomial.
The signed monomials act by left multiplication, so the combined
image has $32\cdot24=768$ elements. Its commutant consists of
right multiplications by invariant elements. For $|A|\ge2$ a
transposition in $A$ changes the sign of $e_A$ and fixes the
subset. Thus only the scalar and the sum of the four generators
remain, giving dimension two.

With two hash labels there are eight affine maps
$\mathbb F_2^2\to\mathbb F_2$. The regular Clifford algebra of the
labels has dimension four, so the representation has dimension
$32$. Its four generator operators give a bilinear action on
$\mathbb C^4\times\mathbb C^{32}$, or a $32$-by-$128$ matrix after
linearization. For each of the six pairs of points, four of the
eight maps identify that pair. The anticommutator is
$2I$ on the collision space and zero on its complement.
Its squared normalized Hilbert--Schmidt norm is $4(4/8)=2$, as
predicted by $4/M$ at $M=2$. Affine changes of coordinates permute
the maps by precomposition and carry the six collision projections
to one another.

\subsection*{Open question}
Does the fixed game $\mathcal C$ force $\Omega(1/\varepsilon)$ one-way distillable entanglement in both directions? The tapered construction attains this upper order. The logarithmic loss in the lower estimate comes from transporting all of the pair relations through finite diagrams.

\end{document}